\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in,includefoot,footskip=19pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[OT1]{fontenc}

\usepackage[pagebackref,colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Integer programming in single-exponential time},
  pdfauthor={Brayden Letwin, Victor Reis, and Thomas Rothvoss},
  pdfsubject={Research draft on integer programming in fixed dimension},
  pdfkeywords={Integer programming, nested projections, lattice coverings, Wills functional, stable lattices}}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\or (Cited on p.~#2.)\else (Cited on pp.~#2.)\fi}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}

\DeclareMathOperator{\Var}{Var}
\newcommand{\dd}{\mathrm d}
\newcommand{\dbar}{\bar\partial}
\hypersetup{bookmarksdepth=2}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\vol}{vol}\DeclareMathOperator{\nd}{nd}
\DeclareMathOperator{\rk}{rank}\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cov}{Cov}\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\dist}{dist}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\poly}{\operatorname{poly}}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\W}{\mathcal W}
\newcommand{\cP}{\mathcal P}
\newcommand{\av}{\mathop{\mathrm{av}}\nolimits}
\newcommand{\energy}{\mathcal E}

\title{Integer programming in single-exponential time}
\author{Brayden Letwin}
\address{Brayden Letwin, Department of Mathematics, University of Washington,
Seattle, WA 98195, USA}
\email{letwin@uw.edu}
\author{Victor Reis}
\address{Victor Reis, Microsoft Research}
\email{victorol@microsoft.com}
\author{Thomas Rothvoss}
\address{Thomas Rothvoss, Department of Mathematics, University of Washington,
Seattle, WA 98195, USA}
\email{rothvoss@uw.edu}
\date{Research draft, December 12, 2026}
\begin{document}
\begin{abstract}
We propose two randomized algorithms for finding a lattice point
in a convex body given by a separation oracle. Both run in time
$2^{O(n)}$ times a polynomial in the encoding length of the lattice
basis and the logarithm of an outer radius. The first weights
fibers by their Wills functional and uses a Gaussian integral to
decide when to change the metric or certify feasibility. The
second moves directions down a chain of nested projections and
enumerates lattice values only at the bottom. We also prove
$S+4\sqrt{P_K}\,K=\R^n$ for stable lattices $S$ and isotropic
convex bodies $K$ with Poincar\'e constant $P_K$.
\end{abstract}
\maketitle

\begingroup
\small
\leftskip=3pc
\rightskip=3pc
\noindent\textsc{AI Use:} The authors had been working on this problem
together since August 2026 and had conjectured \namedref{Theorem}{thm:main}
for several months. In October, they proved a weaker
$O(\sqrt{\log n})$ bound \cite[version~1]{LRR}. Astra 6.2 proved
the tight flatness bound but could not prove \namedref{Theorem}{thm:main}.
Astra 6.3 first proved \namedref{Theorem}{thm:main} for a cube $K$,
then extended the proof to every isotropic convex body and obtained
an $O(\log n)^n$-time algorithm for integer programming.
Using the same theorem, Astra 6.3 further improved the running time
to $O(\log\log n)^n$. After a short conversation, the running time improved
first to $O(\log^* n)^n$ and then to $2^{O(n)}$.\par
\endgroup

\begingroup
  \setcounter{tocdepth}{1}
  \hypersetup{linktoc=page}
  \linespread{1.32}\selectfont
  \tableofcontents
  \setcounter{tocdepth}{2}
\endgroup
\clearpage

\section*{Introduction}

Does the rational polyhedron $K=\{x\in\R^n:Ax\le b\}$ contain an
integer point? With binary variables we can try all $2^n$ assignments.
With unrestricted integers, even one variable can take exponentially
many values in the input length. Can we still solve the problem in
$2^{O(n)}$ time, up to a polynomial in that length? We suppress polynomial input factors in the historical bounds below.

\subsection*{From hyperplanes to projections}
The flatness theorem goes back to Khinchin in 1948 \cite{KL88,Khi}.
If a convex body $K$ misses $\Z^n$, some nonzero $a\in\Z^n$ makes
$\{\ip ax:x\in K\}$ an interval of length bounded in terms of $n$ alone. Each integer $k$ in this interval gives one possible
equation $\ip ax=k$, reducing the dimension by one. In 1983 Lenstra
\cite{Len} used lattice basis reduction to find an integer point or a
direction in which to branch. This gave a polynomial-time algorithm
for every fixed $n$.

In 1987 Kannan \cite{Kan} obtained $n^{O(n)}$ time by fixing several
coordinates at once. Project $K$ and the lattice onto a $d$-dimensional
space, enumerate the lattice points in the projection, and recurse on the
\emph{fiber} above each point. This removes $d$ dimensions. If each such
step produces at most $B^d$ children, the tree has at most $B^n$ leaves.

Several improvements followed around 2010.
Micciancio and Voulgaris \cite{MV} solved the Euclidean closest vector
problem in deterministic $2^{O(n)}$ time using Voronoi cells.
Hildebrand and K\"oppe \cite{HK} obtained a $2^{O(n)}n^{2n}$ bound for
integer programming. Dadush, Peikert and Vempala \cite{DPV} used
coverings by ellipsoids to enumerate lattice points in general convex
bodies, giving an expected $n^{(4/3+o(1))n}$ bound. In 2012 Dadush
\cite{Dad12} reached $2^{O(n)}n^n$. A decade later, Dadush, Eisenbrand
and Rothvoss \cite{DER} matched this bound by guessing the residues of a
solution modulo an integer of order $n$ and using approximate integer
programming for each guess.

\subsection*{How small can a projection be?}
For a full-rank lattice $\Lambda$ and a convex body $K$ in $\R^n$,
the covering radius $\mu(\Lambda,K)$ is the least $s\ge0$ such that
$\Lambda+sK=\R^n$. A covering projects to a covering, so $P(sK)$ must
have volume at least the covolume $\det(P\Lambda)$ of the projected
lattice. This gives the lower bound below. In 1988 Kannan and
Lov\'asz \cite{KL88} proved the upper bound.
\[
 \mu_{\mathrm{KL}}(\Lambda,K)
 :=\max_{P}\left(\frac{\det(P\Lambda)}{\vol_d(PK)}\right)^{1/d}
 \ \le\ \mu(\Lambda,K)\ \le\ n\,\mu_{\mathrm{KL}}(\Lambda,K).
\]
The maximum runs over orthogonal projections $P$ of positive rank
$d$ for which $P\Lambda$ is a lattice.

\subsection*{The logarithmic gap}
The following simplex of Kannan and Lov\'asz \cite{KL88} explains
why the factor $n$ cannot be replaced by a constant. Take
\[
 \Lambda=\Z^n,\qquad
 K=\operatorname{conv}\{0,e_1,2e_2,\ldots,ne_n\}.
\]
A point $x$ belongs to $\Z^n+sK$ exactly when
$\sum_{i=1}^n (x_i-\lfloor x_i\rfloor)/i\le s$. Indeed, rounding down
in each coordinate leaves the smallest possible nonnegative residual.
Taking the supremum over the fractional parts gives
\[
       \mu(\Z^n,K)=H_n:=\sum_{i=1}^n\frac{1}{i}.
\]
Yet every projection in the
maximum above has $\vol_d(PK)\ge\det(P\Z^n)$. To see this, choose $d$
independent vectors $Pe_{i_1},\ldots,Pe_{i_d}$. Their parallelepiped
has volume at least $\det(P\Z^n)$, and the simplex they give in $PK$
has volume $i_1\cdots i_d/d!$ times as large. This factor is at least
one. Equality holds for the identity projection, so
$\mu_{\mathrm{KL}}(\Z^n,K)=1$.

Take $s=H_n/2$. Some translate of $sK$ misses $\Z^n$. Yet for
\emph{every} such projection $P$, the average number of points of
$P\Z^n$ in a translate of $P(sK)$ is
\[
 \frac{\vol_d(P(sK))}{\det(P\Z^n)}\ \ge\ (H_n/2)^d,
\]
by averaging the shift over a fundamental cell. The worst shift can depend on $P$.
This is a lower bound on the maximum count over translates. It gives
no such bound on the size of a recursion tree for any one input.

\subsection*{Subspace flatness and integer programming}
In his 2012 thesis Dadush \cite[Chapter 7]{Dad12} conjectured that $\mu\le O(\log(2n))\mu_{\mathrm{KL}}$
and explained its algorithmic significance. Given a projection whose lower bound is within a factor $r$ of
$\mu$, one can arrange the recursion to have at most $(Cr)^d$
branches in a step of rank $d$ \cite{AC,RR}. The algorithm must
also find such a projection.

In 2016 Dadush and Regev \cite{DR} related the case of ellipsoids
to a question about short lattice vectors. How many can there be if
every nonzero sublattice has determinant at least one? The reverse
Minkowski theorem of Regev and Stephens-Davidowitz \cite{RS} gave
a bound on their Gaussian mass in 2017. In 2019 Dadush \cite{Dad19}
used discrete Gaussian samples to search for dense sublattices in
$2^{O(n)}$ time. His algorithm approximates the minimum of
$(\det D)^{1/\rk D}$ over nonzero sublattices $D$ within
$O(\log(2n))$. \namedref{Appendix}{sec:dsp} gives a different search
procedure with a constant approximation factor.

In 2023 Reis and Rothvoss \cite{RR} proved
$\mu\le O(\log^3(2n))\mu_{\mathrm{KL}}$. Their algorithm found a
projection with factor
$O(\log^4(2n))$, giving randomized time $2^{O(n)}(\log(2n))^{4n}$.
In 2026 Letwin, Reis and Rothvoss \cite{LRR} improved the existence
bound to $O(\log^{3/2}(2n))$. Augustino and Chakrabarti \cite{AC}
then found projections with factor $O(\log^2(2n))$, giving classical
time $2^{O(n)}(\log(2n))^{2n}$ and a quantum algorithm using
$2^{O(n)}(\log(2n))^n$ gates.

\subsection*{Why the fibers matter}
In the simplex above, the fiber at $x_1=t$ is a translate of the
fiber at zero scaled by $1-t$. Already at $t=1/2$ its volume has
fallen by a factor of $2^{n-1}$. Counting each branch at the cost
of the largest fiber loses this information. We assign a weight to
each fiber and show that the \emph{sum} of the children's costs in
a branch of rank $d$ is at most $C^d$ times the parent's cost.
In particular, a large number of children is affordable if most
of their fibers are small. The remaining question is how to measure
a fiber. Volume alone would give zero weight to a single point,
even though that point could be the only solution. Our first
algorithm uses a Gaussian integral. The second uses the largest
normalized volume of a section, allowing zero-dimensional sections.
Both give every nonempty fiber weight at least one.

\newpage
\section{Main results and proof idea}\label{sec:main}

We follow Reis and Rothvoss \cite[Theorem~5]{RR}. Write $B_2^n$ for the Euclidean unit ball.

\begin{theorem}[Integer programming]\label{main}
Let $K\subseteq r B_2^n$ be a convex body given by a separation
oracle, where $r\ge1$ is a known integer. Let $\Lambda=B\Z^n$ for
a nonsingular matrix $B\in\Q^{n\times n}$. For $0<\delta<1/2$,
a randomized algorithm finds a point of $K\cap\Lambda$ or correctly
reports that $K\cap\Lambda=\varnothing$, with probability at least
$1-\delta$, in time
\[
          2^{O(n)}\poly\bigl(\log(2r),\operatorname{enc}(B),
                                 \log(1/\delta)\bigr).
\]
\end{theorem}

Here $\operatorname{enc}(B)$ is the binary length of the basis.
On a rational query $x$ the oracle either confirms $x\in K$ or
returns $a\in\Q^n$ with $\ip ax>\sup_{y\in K}\ip ay$. We count
bit operations and oracle calls, assuming replies of polynomial
length in the input and query lengths. No inner ball is required. Both proofs apply
to compact convex sets that are empty or lower-dimensional.

\begin{corollary}[Integer linear programming]\label{cor:ilp}
Given $A\in\Q^{m\times n}$ and $b\in\Q^m$, one can find a point
$x\in\Z^n$ satisfying $Ax\le b$ or decide that none exists.
Given also $c\in\Q^n$, one can solve
\[
               \max\{c^\top x:Ax\le b,\ x\in\Z^n\},
\]
including detection of infeasibility and unboundedness.
For $0<\delta<1/2$ and input of binary length $L$, both tasks take randomized time
$2^{O(n)}\poly(L,\log(1/\delta))$ with success probability at least
$1-\delta$.
\end{corollary}

The inequalities give a separation oracle. We bound the search
region and reduce optimization to feasibility in
\namedref{Section}{sec:ilp}.

In particular, the same bound applies to exact closest vector in the
$\ell_\infty$ norm. After clearing denominators in a basis $B$ and
target $t$, minimize the integer $r$ subject to
$-r\mathbf1\le Bz-t\le r\mathbf1$ in $n+1$ integer variables $(z,r)$.

\subsection{Stable lattice coverings}
Our geometric result concerns coverings by lattice translates. A full-rank lattice
$S\subset\R^m$ is \emph{stable} if it has covolume one and every nonzero
sublattice has covolume at least one in its span. A body $K$ is
\emph{isotropic} if a uniform point $X$ of $K$ has mean zero and
covariance $I$. Write $P_K$ for the least constant such that
$\Var f(X)\le P_K\,\E\|\nabla f(X)\|^2$ for every smooth $f$.

\begin{theorem}[Stable lattice covering]\label{thm:main}
If $S$ is stable and $K$ is isotropic in $\R^m$, then
\[
                    S+4\sqrt{P_K}\,K=\R^m .
\]
In particular, $S+C_*K=\R^m$ for an absolute constant $C_*$.
\end{theorem}

The last assertion uses the dimension-free Poincar\'e bound of
Bizeul, Klartag and Lehec \cite[Theorem~1.1]{KLS}. The body may be
asymmetric.

For stable $S$ and $0\in\operatorname{int}K$, Letwin, Reis and
Rothvoss \cite[Theorem~1.2]{LRR} proved
$\mu(S,K)\le\sqrt{2e/\pi}\,\E\|G\|_K$, where $G$ is standard Gaussian
and $\|x\|_K=\inf\{s>0:x\in sK\}$. For isotropic $K$ this gives
$O(\sqrt{\log(2m)})$ by the mean-norm bound of Bizeul and Klartag
\cite{Biz,BK}. The cube $[-\sqrt3,\sqrt3]^m$ illustrates the loss.
Its Gaussian mean norm grows as $\sqrt{\log(2m)}$, while rounding
gives covering radius $1/(2\sqrt3)$ for $\Z^m$.

\subsection{The Gaussian fiber algorithm}
Write $y$ for the coordinates in the current projection and $K_y$ for
the fiber in the remaining space $E$. We call $y$ \emph{visible}
and the coordinates in $E$ \emph{hidden}. Making a coordinate visible
leaves its value free. A branch fixes a projected lattice value.

Choose an invertible linear map $T$ on $E$ and give $y$ the weight
\begin{equation}\label{weight}
 h(y)=\W(TK_y),\qquad
 \W(B)=\int_E e^{-\pi\dist(z,B)^2}\,\dd z,\qquad
 \W(\varnothing)=0 .
\end{equation}
This is Hadwiger's integral formula \cite{Had} for the Wills functional
\cite{Wills}. A point has weight one. An interval of length $\ell$
in the metric $Tx=tx$ has weight $1+t\ell$, since the two Gaussian
tails integrate to one. Its logarithmic derivative is
\[
         \frac{d\log(1+t\ell)}{d\log t}=\frac{t\ell}{1+t\ell}.
\]
While $t\ell$ is small, we can stretch the metric substantially at
little cost. Stretching the lattice along with the body preserves
feasibility and brings a new direction closer to becoming visible.

We start with an empty projection and a metric so small that the
entire body costs at most two. A branch fixing $d$ coordinates or an
enlargement revealing $d$ coordinates costs at most a factor $C^d$. Each
coordinate is revealed and fixed at most once on a path. The issue is
to pay for stretches, which can occur many times without reducing
the dimension. We bound their cumulative cost using determinants in
the hidden dual lattice. If every available stretch is expensive, a
single fiber over the mean visible point covers the hidden space at
half scale. Combining it with a half-scale cover in the projection
certifies feasibility, even when the mean is not a lattice point.

Sections~\ref{sec:tree}--\ref{sec:bits} give the Gaussian algorithm.
Sections~\ref{sec:proof} and~\ref{sec:loss} prove the geometric
theorem on Minkowski averages. \namedref{Section}{sec:nested}
gives a second proof of \namedref{Theorem}{main} in the same
oracle model. It uses a chain of projections and weights section
volumes by a different exponent at each level.

\section{The decision procedure}\label{sec:tree}
We describe the recursion assuming successful subroutine calls.
The three estimates stated in \namedref{Section}{estimates} suffice
to prove correctness and bound the size of the tree.

\subsection{The state and its cost}
Put $L=\operatorname{enc}(B)+\lceil\log_2(2r)\rceil$ and assume $n\ge1$.
Replace $K$ by $B^{-1}K$. The lattice becomes $\Z^n$, and a
separating normal $a$ at $Bx$ pulls back to $B^\top a$ at $x$.
Choose an integer $R_0\ge\max\{1,r\|B^{-1}\|\}$ of polynomial bit
length, for instance using the Frobenius norm. We keep the name
$K$ for the transformed set, now contained in $R_0B_2^n$.

Each node works in a rational affine space $A$, initially $\R^n$.
It asks whether the exact section $K\cap A$ meets the affine lattice
$A\cap\Z^n=z_0+L_0$. We discard empty affine lattices and abbreviate
the current section to $K$. We use coordinates relative to an origin
in $A$ and denote its direction space by $V$.
Split the coordinates as $(y,x)$ using the
rational projection $\Pi(y,x)=y$. Write
\[
 Y=\Pi K,\qquad E=\ker\Pi,\qquad K_y=\{x\in E:(y,x)\in K\},
 \qquad \Gamma=\Pi L_0,\qquad \Lambda=L_0\cap E .
\]
Above a projected lattice value the remaining lattice is a translate
of $\Lambda$. The shift can depend on the value. A different linear
splitting simply translates each fiber, leaving its weight unchanged.

When the section has interior in $A$, the visible density is
proportional to $h$ from \eqref{weight}, where
$T^\top T$ specifies the metric on $E$. The function $h$ is log-concave
by Pr\'ekopa's theorem \cite{Pre}. Indeed, the squared distance to $TK_y$
is jointly convex in $(y,z)$, by interpolating nearest points.
Compactness and the Gaussian tail give upper semicontinuity. Moreover
$h\ge1$ throughout $Y$, even at a fiber consisting of a single point,
and $h=0$ outside $Y$.

A later branch can restrict $h$ to any one of many affine sections.
We therefore charge a node the largest normalized mass of a section,
\begin{equation}\label{potential}
      \Phi=\Phi_\Gamma(h)
       =\sup_{J,u}\frac{\int_{u+J}h}{\det(\Gamma\cap J)} .
\end{equation}
Here $J$ is spanned by vectors of $\Gamma$ and $u$ is arbitrary.
We use covolume in the span, with determinant and point volume one in
dimension zero. Thus the full space contributes $(\int h)/\det\Gamma$
and a point contributes its weight. A simultaneous change of visible
coordinates preserves every ratio. This definition also works for thin sections, and $\Phi=0$ for
the empty set. We never compute $\Phi$.

At the root $E=\R^n$. Set $\sigma=1/(10nR_0)$ and $T=\sigma I$.
The Wills functional is monotone
under inclusion and multiplicative on orthogonal products. Enclosing
$TK$ in a cube therefore gives
\[
               \Phi=\W(TK)\le(1+2\sigma R_0)^n\le2.
\]

\subsection{Selecting a block of coordinates}\label{sec:latt}
For a lattice $D$ let $D^*$ denote its dual in its span. Write
\[
  \nd(D)=(\det D)^{1/\rk D},\qquad
  \tau(D)=\min_{0\ne N\subseteq D}\nd(N),\qquad \tau(0)=+\infty .
\]
For positive rank, $\nd(D)$ is the normalized determinant. The minimum
is attained by discreteness of exterior powers. We may take $N$
\emph{primitive}, meaning $N=D\cap\spn N$, since passing to this
intersection only decreases covolume. We call such a span $D$-rational.

Write $P_F$ for orthogonal projection onto $F$ and $D/N$ for the
projection of $D$ off $\spn N$. Completing a primitive basis gives,
for $D$-rational $F$,
\[
 \det D=\det(D\cap F)\det(P_{F^\perp}D),\quad
 (P_{F^\perp}D)^*=D^*\cap F^\perp,\quad (D\cap F)^*=P_FD^* .
\]
For a sublattice $N\subseteq D$, we have
$\det N\ge\det(N\cap F)\det(P_{F^\perp}N)$ since projecting off
$F$ can shorten directions further. If $D$ is stable, each quotient of $D$ has determinant at most
one, so $D^*$ is stable as well.

\namedref{Appendix}{sec:dsp} gives the following search algorithm.
Throughout, $c,C$ denote absolute constants that may vary.

\begin{proposition}\label{dsp}
In a nonzero rational lattice $D$ of rank $m$ one can find a primitive
nonzero $N$ with $\nd(N)\le A_0\tau(D)$ for an absolute integer $A_0$
in randomized time $2^{O(m)}\poly(L,\log(1/\delta))$ with error
probability at most $\delta$. Rational inner products are allowed.
\end{proposition}

We select a block that leaves no dense sublattice in the quotient
and itself has no sparse quotient.

\begin{lemma}[Choice of a block]\label{cut}
For a rational threshold $b\ge1$ one can find a primitive $N\subseteq D$, possibly zero,
with $W=\spn N$, such that
\begin{equation}\label{cutprops}
       \tau(P_{W^\perp}D)\ge b,\qquad
       \nd(N/N')\le C_1 b
           \quad\text{for every proper primitive }N'\subset N .
\end{equation}
Here $C_1=4A_0^2$. The algorithm uses polynomially many calls to
\namedref{Proposition}{dsp}.
\end{lemma}
\begin{proof}
Write $m=\rk D$. Start at $N=0$ and increase
$\rk N\log(2A_0 b)-\log\det N$ by either of two moves.
\begin{enumerate}
\item Search in $P_{W^\perp}D$. If the answer has normalized
determinant at most $A_0 b$, lift it together with $N$.
\item Search in $N^*$. If the answer has normalized determinant
at most $1/(4A_0 b)$, remove the corresponding quotient of $N$
by intersecting $N$ with the annihilator of the answer.
\end{enumerate}
Skip empty search spaces. After each move restart the tests.
Each move increases this objective by at least $\log 2$
per dimension changed, by the quotient identities. At termination
the two approximation guarantees give \eqref{cutprops}.
The objective is bounded by $m\max\{0,\log(2A_0 b/\tau(D))\}$, polynomial
in the input length. Every visited determinant is at most
$(2A_0b)^m$. The minor bounds for primitive bases in
\namedref{Section}{sec:bits} thus give polynomial encoding lengths.
\end{proof}

\subsection{The three estimates}\label{estimates}
To choose a branch, put the covariance of the visible law between
$I/2$ and $2I$ by a change of coordinates. Let $H$ be the span
returned by \namedref{Lemma}{cut} on $\Gamma^*$ at a sufficiently
large absolute integer scale $a$.

\begin{lemma}[Branching]\label{branch}
If $H=0$, then $\Gamma+Y/2$ covers the visible space and
$\Phi_\Gamma(h)=(\int h)/\det\Gamma$. Every proper section contributes
at most $\Phi_\Gamma(h)/4$ to \eqref{potential}.

If $d=\dim H>0$, put $F=H^\perp$, $\Delta=P_H\Gamma$ and
$\Gamma_0=\Gamma\cap F$. Write $h_u(w)=h(u+w)$ for $w\in F$.
For every shift $b'\in H$,
\begin{equation}\label{br}
     \sum_{u\in b'+\Delta}\Phi_{\Gamma_0}(h_u)\le C^d\Phi_\Gamma(h).
\end{equation}
\end{lemma}

Next consider making coordinates visible. In metric coordinates write
$S=T\Lambda$ and $D=S^*$. Apply \namedref{Lemma}{cut} to $D$ at an absolute
integer scale $b_0$. If the answer has positive rank, let $H$ be its
span and add $P_HTx$ to the visible coordinates. The metric on the
remaining space is the restriction of the old one.

\begin{lemma}[Enlarging the projection]\label{expose}
Revealing $d=\dim H$ coordinates in this way gives a new hidden dual
$P_{H^\perp}D$ and increases the section potential by a factor at most
$C^d$.
\end{lemma}

Finally suppose neither move applies. We have to decide whether to
stretch the metric or stop. Let $W(T)=\int h(y)\,\dd y$. Draw $(y,Z)$
with joint density $e^{-\pi\dist(z,TK_y)^2}/W(T)$, let $X$ be the
nearest point of $TK_y$ to $Z$, and define
\[
           R=Z-X,\qquad M=I-2\pi\,\E RR^\top .
\]
The same matrix controls growth under a stretch and detects a covering.

\begin{lemma}[Stretching or covering]\label{lem:gaussdetail}
We have $0\preceq M\preceq I$. For any unit vector $v$ and
$T'=e^{s vv^\top}T$ with $0<s<1/10$, the new weight $h'$ satisfies
\begin{equation}\label{finite}
   h\le h'\le e^s h,\qquad
   \log\frac{W(T')}{W(T)}\le s\,v^\top Mv+Cs^2 .
\end{equation}
Let $0=W_0\subseteq\cdots\subseteq W_k=E$ be nested $D$-rational
subspaces, with $P_j=P_{W_j}$ and
$\tau(P_{W_{j-1}^\perp}D)\ge b_{j-1}>0$. If
\begin{equation}\label{eq:gaussprefix}
       P_j M P_j\succeq\delta_j P_j\qquad(1\le j\le k)
\end{equation}
for $0<\delta_j<1$, then the fiber at $\bar y=\E y$ satisfies
\[
 \mu(\Lambda,K_{\bar y})
       \le\sum_{j:W_j\ne W_{j-1}}\frac{14}{b_{j-1}\delta_j^{3/2}}.
\]
\end{lemma}

\subsection{The scales}
A small derivative in a very sparse part of the dual may require
a long stretch. We therefore require a smaller derivative there.
Choose an integer $R_*>2C_1$ and put
\[
 b_j=b_0 R_*^j,\qquad \delta_j=(j+1)^{-4}\quad(j\ge1).
\]
For a sufficiently large absolute integer $b_0\ge4$ we have
\begin{equation}\label{series}
  \sum_{j\ge1}\frac{14}{b_{j-1}\delta_j^{3/2}}\le\tfrac12,\qquad
  \sum_{j\ge1}\delta_j\log(2C_1 b_j)=O(1).
\end{equation}
The first series converges by geometric decay and gives a half-scale
covering. The second converges since $\log b_j=O(j)$ and will bound
the cost of stretching.

Apply \namedref{Lemma}{cut} separately to $D$ at each scale $b_j$ and
write $N_j$ for the answer and $W_j$ for its span. These spaces are
automatically nested. Otherwise projecting $N_j$ off $W_{j+1}$
would give a nonzero lattice of normalized determinant at most
$C_1 b_j$ by the quotient bound and at least $b_{j+1}$ by the
residual bound in \eqref{cutprops}.

Let $J\ge1$ be the first positive index with
$b_J>1/\sigma$. This is polynomial in $L$. The last space $W_J$
will always equal $E$ in the current metric. Indeed, $\Lambda$
is a primitive section of $\Z^n$, so its dual is generated by
projections of the standard unit vectors. The least singular value
of $T$ is always at least $\sigma$ by restriction and expansion.
Thus $S^*$ is generated by vectors of length at most $1/\sigma$.
Any nonzero residual quotient would violate \eqref{cutprops}.

\subsection{The recursion}\label{sec:decision}
Start with the empty projection and $T=\sigma I$. At each node proceed as follows.
\begin{enumerate}
\item \emph{Check the section.} Reject if the affine lattice is
empty or $A$ misses $R_0B_2^n$. In dimension zero test the only
point directly. Otherwise \namedref{Section}{sec:box} either
certifies emptiness, finds a relative inner ball, or finds a proper
hyperplane of $A$ containing every feasible lattice point.
Reject in the first case. In the last case restrict to that
hyperplane as described below and restart. With an inner ball,
continue to step 2.
\item \emph{Branch if possible.} In positive visible dimension,
change coordinates so the law proportional to $h$ has covariance
between $I/2$ and $2I$. Apply \namedref{Lemma}{branch}. For a nonzero
block, list the points of $P_H\Pi z_0+\Delta$ in $P_HY$. The list
may contain additional points of that lattice.
For each listed $u$, recurse on the exact section $P_H y=u$,
retaining the other visible coordinates. Accept exactly when some
child accepts.
\item \emph{Try to enlarge the projection.} We now have a visible
covering at scale $1/2$. If $E=0$, accept. Otherwise apply
\namedref{Lemma}{cut} to $D=S^*$ at scale $b_0$. If $W_0\ne0$, make
its coordinates visible by \namedref{Lemma}{expose} and restart.
\item \emph{Cover or stretch.} With $W_0=0$, find the remaining
$W_j$ for $1\le j\le J$. Use the matrix $M$ above
to make one of the following choices.
\begin{itemize}
\item Certify $P_jMP_j\succeq\delta_j P_j$ for all $j$, and accept.
\item Find an index $j$ and a unit $v\in W_j$ with
$v^\top Mv\le 2\delta_j$. Stretch $T$ along $v$ by the factor
$1+q=e^s$, where $q=c\delta_J$ for a sufficiently small positive
rational constant $c$. Round the metric outward as in
\namedref{Section}{sec:metric} and restart.
\end{itemize}
\end{enumerate}
The alternatives in step 4 overlap to allow additive error in $M$.
When there are no visible coordinates, the visible covering holds
automatically.

\smallskip\noindent\emph{Restricting to one lattice layer.}
First discard the new affine space if it misses $\Z^n$ or the
outer ball. Restrict $\Pi$ to the new direction space, use its image
as the visible space and restrict the metric to its kernel $E'$.
If $E'=E$, this simply fixes a visible coordinate. Otherwise $E'$
has codimension one in $E$. Restricting the metric can then make
the hidden dual very dense. Apply \namedref{Lemma}{cut} at scale
$b_0$ to this dual immediately and reveal the returned block by
\namedref{Lemma}{expose}. We count the restriction and this
enlargement as one step.

\subsection{Why a covering certifies feasibility}\label{sec:halves}
Step 1 preserves every solution. In step 2 every feasible point maps
to a listed value, and any extra value outside $P_HY$ gives an empty
section. Enlarging the projection and
stretching the metric leave the feasible points unchanged. It remains
to justify acceptance without enumeration.

By \namedref{Lemma}{lem:gaussdetail} and \eqref{series}, a successful test in
step 4 gives $\Lambda+K_{\bar y}/2=E$. Step 2 already gave
$\Gamma+Y/2$ equal to the visible space. To see how the halves fit
together, fix any target $z$. Use the second cover to write
\[
        \Pi z-\bar y/2=\gamma+y_1/2,\qquad
        \gamma\in\Gamma,\quad y_1\in Y .
\]
Lift $\gamma$ to $\ell\in L_0$ and $y_1$ to $k_1\in K$.
Then $z-\ell-k_1/2$ has visible coordinate $\bar y/2$. The first
cover writes this residual as $\lambda+k_2/2$ with
$\lambda\in\Lambda$ and $k_2\in K$ over $\bar y$. Hence
\[
                z=(\ell+\lambda)+(k_1+k_2)/2\in L_0+K .
\]
Taking $z=z_0$ gives a point of $K$ in $z_0+L_0$. In step 3, where $E=0$, choose any $k_2\in K$ and set
$\bar y=\Pi k_2$ at the outset. The residual then equals $k_2/2$.

\subsection{Paying for the stretches}
Stretching a direction by $e^s$ contracts the dual in that direction
by $e^{-s}$. To track this contraction, put
\begin{equation}\label{price}
 \cP_j(D)=\max_{N\subseteq D}
        \bigl(\rk N\log(2C_1 b_j)-\log\det N\bigr),
 \qquad \mathcal A(D)=\sum_{j=1}^J\delta_j\,\cP_j(D).
\end{equation}
The maximum includes $N=0$ and exists by discreteness of exterior
powers. Every maximizer contains $N_j$. Indeed, it is primitive,
and its quotient in $D$ has minimum normalized determinant at least
$2C_1b_j$, since otherwise we could enlarge the maximizer.
Projecting $N_j$ onto that quotient now gives zero by
\eqref{cutprops}, just as in the nesting argument.

At every node $\tau(D)\ge1$. Initially $D=\sigma^{-1}\Z^n$. Enlarging the projection
leaves $\tau\ge b_0$ in the quotient, and a stretch is made only
from $\tau\ge b_0$ and contracts the dual by a factor of at most
two, including rounding. A branch does not change $D$. The combined step for a single
layer either leaves $D$ unchanged or restores $\tau\ge b_0$ before
the next node. Thus
\begin{equation}\label{budget}
 0\le\mathcal A(D)\le n\sum_{j\ge1}\delta_j\log(2C_1 b_j)=O(n).
\end{equation}

\emph{Stretch.} By \namedref{Lemma}{branch}, before a stretch the full
normalized integral equals $\Phi_\Gamma(h)$, and each proper
section contributes at most a quarter of this. By \eqref{finite}
and the rounding guarantee the pointwise increase is at most two,
and the full integral cannot decrease. Hence the full normalized
integral still attains $\Phi$. As $s\le c\delta_J\le c\delta_j$, we get
\[
                  \log(\Phi'/\Phi)\le C_2 s\delta_j .
\]
The dual changes first by $e^{-s vv^\top}$. A maximizing
sublattice in \eqref{price} for this $j$ contains $N_j$ and hence
has $v$ in its span. Its determinant decreases by exactly $e^{-s}$.
All other $\cP_i$ are nondecreasing under a contraction of the dual.
The outward rounding is another such contraction up to an isometry.
Thus $\mathcal A(D')-\mathcal A(D)\ge s\delta_j$.

\emph{Enlargement by $d$ coordinates.} The new dual is the orthogonal quotient
by the newly visible span. For each $j$ project a maximizing sublattice
in \eqref{price} onto this quotient. Its rank drops by at most $d$
and its determinant cannot increase, since the intersection with
the removed span has determinant at least one. Therefore
\[
     \mathcal A(D)-\mathcal A(D')
        \le d\sum_{j\ge1}\delta_j\log(2C_1 b_j)=O(d).
\]
\namedref{Lemma}{expose} gives $\Phi^\prime\le C^d\Phi$.

\emph{Branch of rank $d$.} The hidden data are unchanged. The sum of
the children's potentials is at most $C^d\Phi$ by \namedref{Lemma}{branch}.
In fact the new weight is the restriction of the old one to the
chosen visible fiber, up to changing the splitting.

\emph{Restriction to one layer.} Before the accompanying enlargement,
the visible lattice is a sublattice of the old one, possibly in a
smaller space. At each remaining visible value the new fiber is
an affine section of the old fiber. Its weight cannot increase,
by \eqref{tube} with $J=0$ in the direction removed, or by equality
if $E'=E$. Each new rational section was also available before
the restriction, and its lattice determinant can only increase.
Thus the restriction alone cannot increase $\Phi$.

If the hidden dimension drops by one, let $d$ denote the rank of
the block revealed immediately afterwards, possibly zero.
\namedref{Lemma}{expose} costs at most $C^d$ even for a section
with empty interior. Its proof requires only \eqref{cutprops} for
the block. Restricting the metric projects the dual orthogonally
in metric coordinates. The final dual is therefore a quotient of
the original $D$ by $d+1$ dimensions. Applying the determinant
estimate for enlargement once to this quotient bounds the decrease
in $\mathcal A$ by $O(d+1)$, using $\tau(D)\ge1$ only at the start.

\subsection{Size of the tree}
Put $p=n-\dim E$ and $\ell=n-\dim A$. Thus $0\le\ell\le p\le n$.
Give the node weight
\[
                 \Phi\,e^{-C_2\mathcal A(D)}\,C_3^{-(p+\ell)} .
\]
For a stretch, the increase in $\mathcal A$ pays for that in
$\log\Phi$. For an enlargement or branch of rank $d$, the sum
$p+\ell$ grows by $d$. A restriction to one layer increases $\ell$
by one and $p$ by the total drop in hidden dimension. With $C_3$
large enough the sum of the
children's weights is therefore at most the parent's weight in
all three cases.

The root weight is at most two. By \eqref{budget} the sum of $\Phi$
at any depth is at most $2^{O(n)}$. Every nonempty
section contributes at least one, even if it consists of one point.
Along a path the total decrease of $\mathcal A$ from all quotients
is $O(n)$. Its total increase from stretches is therefore $O(n)$ as
well. Each stretch increases it by at least $s\delta_J$, so the
depth is
\[
             2n+O(n/(s\delta_J))=O(n(J+1)^8)=\poly(L).
\]
This bounds the number of nodes with nonempty sections by
$2^{O(n)}\poly(L)$.

We will also need a bound uniform in the shift. For each projection
$B=P_HY$ enumerated by the algorithm, \eqref{br} and $h\ge1$ on
$Y$ give
\begin{equation}\label{occupancy}
 G(\Delta,B):=\max_{b'}|(b'+\Delta)\cap B|\le C^d\Phi\le 2^{O(n)}.
\end{equation}

The enumeration in \namedref{Section}{sec:enum} thus lists at most
$2^{O(n)}\poly(L)$ candidates per branch. Extra candidates with
empty sections never reach step 2, since they cannot contain an
inner ball. They can only reject or follow a single chain of at
most $n$ restrictions. Charging these chains to the node that
listed them, and allowing one chain for an empty root, gives
$2^{O(n)}\poly(L)$ nodes in total.

\section{The cost of fixing and revealing coordinates}\label{sec:weights}

In \eqref{br} each child can choose its own section in \eqref{potential}.
We will bound all these choices by an integral over a region that
depends only on the projected lattice value.

\subsection{Two estimates for the branching step}
\begin{lemma}[Marginal densities]\label{density-bound}
Let $f$ be a compactly supported upper semicontinuous log-concave
probability density on $\R^r$ with covariance at least $I/2$.
Then $\max f\le C_0^r$ for a universal $C_0$.
The analogous bound in the smaller dimension holds for each
orthogonal marginal, including its actual values at the boundary.
\end{lemma}

\begin{proof}
Pr\'ekopa's theorem \cite{Pre} gives log-concavity of each marginal.
The covariance lower bound passes to it, and reverse Fatou on a
common compact support gives upper semicontinuity. It suffices to
prove the bound for $f$ itself.

Write $\mathcal H=-\int f\log f$. The slicing bound in its
log-concave form \cite[eqs.~(3) and (6)]{KL} gives
$e^{-\mathcal H/r}\det(\Cov f)^{1/(2r)}\le C$. To control the actual
maximum $M=f(x_0)$, integrate
$f((x+t x_0)/(1+t))^{1+t}\ge f(x)M^t$ for $t>0$. This gives
$\int f^{1+t}\ge (1+t)^{-r}M^t$. Taking right derivatives at zero
yields $\log M\le r-\mathcal H$, as required.
\end{proof}

We also need the following consequence of stable lattice covering.
\begin{lemma}[Counting in a ball]\label{ball}
If $\Delta$ has rank $d$ and $\tau(\Delta)\ge c>0$, every ball of
radius $2\sqrt d$ meets a translate of $\Delta$ in at most $C_c^d$
points.
\end{lemma}
\begin{proof}
After scaling by $1/c$, we may contract the lattice injectively to
a stable one. Indeed divide by its minimum normalized determinant,
now at least one. A primitive minimizing sublattice is then stable.
Every sublattice of the orthogonal quotient has determinant at
least one, by lifting it together with that stable sublattice.
Contract the quotient inductively and act by the identity on
the first span. The determinant inequality from
\namedref{Section}{sec:latt} gives stability.

The transformed points lie in a ball of radius $2\sqrt d/c$.
The ball $\sqrt{d+2}\,B_2^d$ is isotropic, so
\namedref{Theorem}{thm:main} bounds the covering radius of the stable lattice
by $O(\sqrt d)$. Its Voronoi cells about the transformed points have
volume one and disjoint interiors. All fit in a ball of volume
$C_c^d$.
\end{proof}

\subsection{Bounding all children by one integral}
\begin{proof}[Proof of \namedref{Lemma}{branch}]
Choose $a\ge4C_0$ so large that \namedref{Corollary}{support} below gives
a covering at scale $1/2$ when $\tau(\Gamma^*)\ge a$ and the
covariance is at least $I/2$. If the selected block is zero, these
conditions hold. For a section of codimension $r$, the ratio of
its normalized integral to the full normalized mass is the marginal
density in the normal space times the covolume of the projected
lattice there. By \namedref{Lemma}{density-bound} and duality this is at
most $(C_0/a)^r$. This proves the gap for proper sections.

Now let $d>0$ and retain the notation of \namedref{Lemma}{branch}. Write
\[
       F_0(u)=\frac{\int_F h_u}{\det\Gamma_0},\qquad
       Z=\int_H F_0(u)\,\dd u .
\]
The density $F_0/Z$ has covariance at most $2I$. A ball $B$ of radius
$2\sqrt d$ about its mean therefore carries at least half the mass,
by Markov's inequality. In particular
$Z\le2\vol_d(B)\max F_0\le C^d\Phi$.
For each $u$ we will prove
\begin{equation}\label{midpoint}
          \Phi_{\Gamma_0}(h_u)\le C^d I_u,\qquad
          I_u=\int_{(u+B)/2} F_0 .
\end{equation}
This suffices. The quotient bound in \eqref{cutprops} gives
$\tau(\Delta)\ge1/(C_1a)$ by duality. A point $x$ belongs to
$(u+B)/2$ only when $u\in2x-B$, so \namedref{Lemma}{ball} bounds the
overlap by $C^d$ for $u\in b'+\Delta$. Thus
$\sum_u I_u\le C^d Z\le C^d\Phi$.

To prove \eqref{midpoint}, fix any $\Gamma_0$-rational section
direction $J\subset F$ of codimension $r$ in $F$, allowing $J=F$.
Set $U=F\cap J^\perp$ and write
\[
  G_v(t)=\frac{\int_{t+J}h_v}{\det(\Gamma_0\cap J)},\qquad
  \dd\nu(t)=\frac{\dd t}{\det(P_U\Gamma_0)},\qquad
  F_0(v)=\int_U G_v\,\dd\nu .
\]
The dual of $P_U\Gamma_0$ is $(P_F\Gamma^*)\cap U$, with minimum
normalized determinant at least $a$ by \eqref{cutprops}. The marginal
density on $H\oplus U$ equals $G_v(t)/(Z\det(P_U\Gamma_0))$.
Consequently
\[
              G_v(t)\le C_0^{d+r}a^{-r}Z\le C_0^d4^{-r}Z .
\]
Fix $z\in U$. Log-concavity at the midpoint of $(u,z)$ and $(v,t)$
and a change of variables give
\[
 F_0((u+v)/2)
 \ge 2^{-r}\sqrt{G_u(z)}\int_U\sqrt{G_v(t)}\,\dd\nu(t)
 \ge C_0^{-d/2}\sqrt{G_u(z)/Z}\,F_0(v).
\]
In the last step we used the upper bound on $G_v$ to cancel the
Jacobian $2^{-r}$. Integrating in $v\in B$ now gives
$I_u\ge2^{-d-1}C_0^{-d/2}\sqrt{ZG_u(z)}$. Since $I_u\le Z$,
we have $G_u(z)\le C^d I_u^2/Z\le C^d I_u$ independently of $J,z$.
Taking the supremum proves \eqref{midpoint}.
\end{proof}

\subsection{Revealing a block}
\begin{proof}[Proof of \namedref{Lemma}{expose}]
Put $H=\spn N$ for the block selected at scale $b_0$ and $F=H^\perp$.
On revealing $u=P_HTx$, the new weight is
\[
 h'(y,u)=\int_F \exp\bigl(-\pi\dist(w,(TK_y-u)\cap F)^2\bigr)\,dw .
\]
Write $\Gamma'$ for the new visible lattice. Its projection to the
old visible coordinates is $\Gamma$, and its lattice in the added
coordinates is $\Delta=P_H S$.

For every affine subspace $u_0+J\subseteq H$,
\begin{equation}\label{tube}
                 \int_{u_0+J}h'(y,u)\,du\le h(y).
\end{equation}
Indeed, in the integral for $h(y)$ write the Gaussian variable as
$u+w+v$ with $u\in u_0+J$, $w\in F$, $v\in H\cap J^\perp$.
Use as competitors the points of $TK_y$ whose $H$-coordinate is $u$.
The extra squared distance is $\|v\|^2$ and the corresponding Gaussian integral is one, also when $J=0$.

For $\Delta$-rational $J\subseteq H$, the factor
$1/\det(\Delta\cap J)$ is the determinant of an orthogonal quotient
of $N=\Delta^*$ and is at most $(C_1 b_0)^{\dim J}$.
For any rational section of the enlarged projection, integrate
over its old visible projection and then along its fibers.
In coordinates of a lattice basis adapted to the kernel, the
normalized measures factor exactly. The projected section lattice is
a sublattice of the full section lattice in the old projection.
Now \eqref{tube} gives the claimed inequality. The dual assertion
follows from $(S\cap F)^*=P_F D$.
\end{proof}

\section{A covering from the Gaussian derivative}\label{sec:stable}

A lower bound on $M$ averages information over many fibers. The
algorithm needs one fiber that covers, and it needs the same fiber
for every block of directions. We first explain how convexity selects
the fiber over the mean. We then use an integration by parts identity
twice, first for isotropic bodies and then for the Gaussian derivative.

\subsection{A covering theorem for averages}
For a compactly supported Lipschitz function $g$ write
$\energy(g)=\int\nabla g\,\nabla g^\top$. Its quadratic form in
direction $v$ is $\int|\partial_v g|^2$. We write $\av_i$ for
the arithmetic mean over a finite nonempty list. All derivatives
of Lipschitz functions in integrals are taken almost everywhere.

\begin{theorem}[Covering a Minkowski average]\label{thm:energy}
Let $L$ be a full lattice in $\R^n$ with $\tau(L^*)\ge1$.
For each convex body $D_i$ in a finite list, let $g_i$ be a
nonnegative Lipschitz function on $\R^n$ supported on $D_i$ with
$\int g_i^2=1$. Then
\[
   \av_i\energy(g_i)\preceq I
    \quad\Longrightarrow\quad
              L+2\big(\av_i D_i\big)=\R^n .
\]
Here $\av_i D_i$ consists of all averages of points $x_i\in D_i$.
\end{theorem}

Sections~\ref{sec:proof} and~\ref{sec:loss} prove this theorem. Only the average matrix needs to be bounded.
Different fibers can have large derivatives in different directions.
For one body the statement is already useful. On
$[-\pi/2,\pi/2]^n$ take $g$ proportional to $\prod_i\cos x_i$
and zero outside. Parity makes the off-diagonal entries zero and
$\energy(g)=I$, so $L+[-\pi,\pi]^n=\R^n$.

For a family of parallel fibers, convexity places the Minkowski
average inside the fiber over the average parameter. This is the
step that specifies which fiber covers.

\begin{corollary}[The fiber at the mean]\label{mean-energy}
Let $H\ne0$ and let $B\subseteq U\oplus H$ be a convex body.
Let $p$ be a smooth probability density on the ambient space
supported on $B$. Set
$B_u=\{x\in H:(u,x)\in B\}$, and let $\bar u$ be the mean of
the $U$-coordinate. If
\[
          \int \frac{|\partial_v p|^2}{p}\le I_0\|v\|^2
                      \qquad(v\in H),
\]
then for any full lattice $\Gamma$ in $H$,
$\mu(\Gamma,B_{\bar u})\le\sqrt{I_0}/\tau(\Gamma^*)$.
The integrand is zero wherever $p=0$.
\end{corollary}
\begin{proof}
Write $a(u)=\int_H p(u,x)\,dx$ and $g_u(x)=\sqrt{p(u,x)/a(u)}$
whenever $a(u)>0$. These are Lipschitz functions in $x$. Indeed
for a smooth nonnegative function $p$ of compact support, Taylor's
theorem gives $|\partial_v p|^2\le 2p\sup|\partial_v^2p|$.
Apply this to bound the derivatives of $\sqrt{p+\eps}$ and let
$\eps\downarrow0$. At any zero of $g_u$ where it is differentiable
its gradient vanishes by nonnegativity. For $u$ sampled with density
$a$, the chain rule on $\{p>0\}$ and Fubini give
\[
                    \E_u\,\energy(g_u)\preceq (I_0/4)I .
\]
Take finite samples for which the empirical means of $u$ and of
the energy matrices converge to their expectations. Such samples
exist by the law of large numbers, since the diagonal entries
are integrable and dominate the absolute mixed entries in pairs.
The fibers used have interior since $a(u)>0$.

Write $t=\tau(\Gamma^*)$. Apply \namedref{Theorem}{thm:energy} to
$L=t\Gamma$ and the sampled fibers dilated by
$b>\sqrt{I_0}/2$. A dilation takes $g$ to
$b^{-\dim H/2}g(\cdot/b)$, dividing its energy by $b^2$.
For large samples the hypothesis holds. The average of the
undilated fibers lies in the fiber over the empirical mean $u'$
by convexity. Thus $\Gamma+(2b/t)B_{u'}$ covers
$H$. For each fixed target only finitely many lattice points are
possible because $B$ is compact. Pass to the limit using closedness
of $B$, then let $b\downarrow\sqrt{I_0}/2$.
\end{proof}

\subsection{From integration by parts to a covering}
An integration by parts identity will give us the density required
by \namedref{Corollary}{mean-energy}. The next lemma allows the identity
to hold in a larger space $V$ than the block $H$ to be covered.

\begin{lemma}[Smoothing]\label{smoothing}
Let $X$ take values in a convex body $B\subset U\oplus V$, with
mean $a$ in its interior. Suppose a random linear map $A$ on $V$
and a random vector $R\in V$ satisfy, for every $v\in V$ and
smooth $f$,
\begin{align}
  \E\ip{Av}{\nabla_V f(X)}&=\E[f(X)\ip vR],\label{ibp}\\
  \E\|(I-A)v\|^2&\le r^3\|v\|^2,\qquad
  \E\ip{v}{R}^2\le b^2\|v\|^2,\qquad 0<r<1 .\label{contraction}
\end{align}
For every nonzero subspace $H\subseteq V$ and every full lattice
$\Gamma$ in $H$,
\[
        \mu\big(\Gamma,(B-a)\cap H\big)
                \le\frac{b}{(1-r)^{3/2}\tau(\Gamma^*)}.
\]
\end{lemma}
\begin{proof}
The point $X$ may have a singular law. We mix it with an independent
smooth point of the same mean. The identity \eqref{ibp} will supply
the derivative in direction $Av$, leaving only the smaller error
$(I-A)v$ to the smooth point.

For a smooth probability density $p$ supported on $B$ with
mean $a$, set
\[
           I(p)=\sup_{\substack{v\in V\\\|v\|=1}}
                     \int\frac{|\partial_v p|^2}{p}.
\]
The infimum $I_*$ over these densities is finite by taking a smooth
radial bump in a small ball about $a$. Let $Y$ be independent of
$(X,A,R)$ with density $p$. Write $S(Y)=-\nabla_V\log p(Y)$.
By integration by parts, $\E S=0$ and $\E\ip vS^2\le I(p)\|v\|^2$.

The point $Z=(1-r)X+rY$ has a smooth density $p'$ supported on $B$
with the same mean. To estimate its derivative, write
$v=Av+(I-A)v$. Use \eqref{ibp} in $X$ for the first term and
integrate by parts in $Y$ for the second. The chain rule gives
\[
  \E\,\partial_v f(Z)=\E[f(Z)Q_v],\qquad
  Q_v=\frac{\ip vR}{1-r}+\frac{\ip{(I-A)v}{S(Y)}}r .
\]
The two summands are orthogonal since the second has conditional
mean zero given $(X,A,R)$. Testing against all smooth $f$ identifies
$-\partial_v\log p'(Z)$ with $\E[Q_v\mid Z]$. Conditional Jensen
and \eqref{contraction} now give
\[
 I(p')\le \frac{b^2}{(1-r)^2}+rI(p),\qquad
 I_*\le\frac{b^2}{(1-r)^3}.
\]
For the second inequality take the infimum in the first and rearrange.
Apply \namedref{Corollary}{mean-energy} to densities approaching $I_*$,
taking all coordinates perpendicular to $H$ as parameters. The fiber
over their mean is a translate of $(B-a)\cap H$.
\end{proof}

\subsection{Isotropic convex bodies and stable lattices}
We give the argument for any isotropic log-concave law on a convex
body $B$, writing $P$ for its Poincar\'e constant and $X$ for a
point of this law. Then $P\ge1$ by testing linear functions and
$P\le P_0$ for a universal constant by \cite[Theorem 1.1]{KLS}.
For each vector $v$,
\[
    |\E[\ip vX f(X)]|
      \le \norm v_2\sqrt{\Var f(X)}
      \le \sqrt P\,\norm v_2\,(\E\norm{\nabla f(X)}_2^2)^{1/2}.
\]
Thus the map $\nabla f\mapsto\E[\ip vX f(X)]$ has a Riesz
representative in the $L^2$ closure of gradients. By uniqueness it depends linearly on $v$, so we may
write it as $A(X)v$ for a random matrix $A(X)$. We have
\begin{equation}\label{eq:stein}
 \E\ip{A(X)v}{\nabla f(X)}=\E[\ip vX f(X)],\qquad
 \E A(X)=I,\qquad \E\norm{A(X)v}_2^2\le P\norm v_2^2 .
\end{equation}
The middle identity follows by taking $f$ linear.

Use \namedref{Lemma}{smoothing} with $V=H$ the full space, $U=0$,
and with matrix $\lambda A(X)$ and vector $\lambda X$, where
$\lambda=1/(2P)$. We may take $b=\lambda$ and
\[
    r^3=1-2\lambda+P\lambda^2=1-\frac3{4P},
               \qquad 1-r\ge\frac1{4P}.
\]
Indeed, expanding the square in \eqref{contraction} gives this
bound by \eqref{eq:stein}. The origin is in the interior by
full covariance and centering. Thus
\[
              \mu(\Gamma,B)\le\frac{4\sqrt P}{\tau(\Gamma^*)}.
\]
For a uniform law and a stable lattice this proves
\namedref{Theorem}{thm:main}. For a general covariance we record the
following consequence.

\begin{corollary}[Covering from covariance]\label{support}
If a convex body $B$ carries a log-concave probability density of
covariance $\Sigma\succeq\sigma^2 I$, $\sigma>0$, then
\[
           \mu(\Gamma,B)\le \frac{4\sqrt{P_0}}{\sigma\,\tau(\Gamma^*)}.
\]
\end{corollary}
\begin{proof}
Center the law and apply $\Sigma^{-1/2}$ to the body and the lattice.
The dual is transformed by $\Sigma^{1/2}$, which increases each
normalized determinant by a factor of at least $\sigma$.
\end{proof}

\subsection{Differentiating the fiber weight}\label{sec:energy}
We return to the variables of \namedref{Lemma}{lem:gaussdetail}.
Write $Y_0$ for the visible space, $D_y=TK_y$ and $P_y$ for
nearest-point projection onto $D_y$. Recall that $X=P_y(Z)$ and
$R=Z-X$. We claim that for every symmetric matrix $H$,
\begin{equation}\label{eq:gaussderivative}
 \left.\frac{d}{dt}\right|_{t=0}
 \log W(e^{tH}T)
          =\tr(HM).
\end{equation}

Substitute $e^{tH}z$ in the integral for $W(e^{tH}T)$.
At $t=0$ the derivative of $\min_{x\in D_y}\|e^{tH}(z-x)\|^2$ is
$2R^\top H R$, by uniqueness and continuity of the minimizer. The
Jacobian contributes $\tr H$ to the logarithmic derivative. Compactness
of $K$ gives an integrable Gaussian bound for differentiation in
a neighborhood of zero. This proves \eqref{eq:gaussderivative}.

The derivative $A=\mathrm{D}P_y(Z)$ with respect to the second argument exists
almost surely, with $0\preceq A\preceq I$. Indeed $P_y$ is $1$-Lipschitz
and is the gradient of the convex function
$\sup_{x\in D_y}\{\langle z,x\rangle-\|x\|^2/2\}$. Integration by parts
conditionally on $y$ gives, for every fixed $v\in E$,
\begin{equation}\label{eq:gaussibp}
 \E\big[\langle Av,\nabla f(X)\rangle\mid y\big]
    =2\pi\,\E\big[\langle v,R\rangle f(X)\mid y\big].
\end{equation}
Here $f$ is smooth, and the logarithmic gradient of the conditional density of $Z$
is $-2\pi R$. The same integration by parts applied componentwise to
$R$ gives $\E[I-A\mid y]=2\pi\,\E[RR^\top\mid y]$.
Thus $M=\E A$ and $0\preceq M\preceq I$.

\subsection{A finite stretch}\label{sec:stretch}
Apply \eqref{eq:gaussderivative} to a single nonempty fiber at
each intermediate metric. Since $0\preceq M\preceq I$, the
logarithmic derivative along $H\succeq0$ is between zero and
$\tr H$, even for a lower-dimensional fiber. This proves the
pointwise part of \eqref{finite}. By polar decomposition any
linear expansion multiplies the weight by at most its absolute
determinant and never decreases it.

For the more precise estimate of the total mass, fix a unit $v$.
For $0\le t\le1/2$ put
\[
 Q_t(y,z)=\pi\min_{x\in D_y}(z-x)^\top(I-tvv^\top)^{-1}(z-x),
 \qquad F(t)=\int e^{-Q_t(y,z)}\,dy\,dz .
\]

With $t=1-e^{-2s}$, changing variables gives
$W(e^{svv^\top}T)=e^s F(t)$. Hence
$(\log F)'(0)=-\alpha$, where
$\alpha=(1-v^\top Mv)/2=\pi\,\E\ip{v}{R}^2$.
The function $Q_t$ is jointly convex in $(y,z,t)$.
Indeed the square in the direction $v$ becomes $u^2/(1-t)$,
a convex function of $(u,t)$, and the minimum is taken over the
convex graph of $y\mapsto D_y$. Pr\'ekopa's theorem makes $\log F$
concave, so its tangent gives the upper bound in
\[
         -\frac{\alpha t}{1-t}
           \le\log\frac{F(t)}{F(0)}\le-\alpha t.
\]
For the lower bound use $X$ as a competitor in $Q_t$, then apply
Jensen's inequality to $\E e^{-(Q_t-Q_0)}$ under the original law.
Since $0\le\alpha\le1/2$, we obtain uniformly
\begin{equation}\label{ratio}
       F(t)/F(0)=1-\tfrac{t}{2}(1-v^\top Mv)+O(t^2).
\end{equation}
Substituting $t=2s+O(s^2)$ proves the rest of \eqref{finite}.
We will use \eqref{ratio} again to estimate $M$.

\subsection{Covering the successive blocks}
\begin{proof}[Completion of the proof of \namedref{Lemma}{lem:gaussdetail}]
Fix a strict inclusion $W_{j-1}\subset W_j$. We want to cover
$H=W_j\cap W_{j-1}^\perp$ without changing any earlier coordinate.
Project the transformed body onto $Y_0\oplus W_j$, giving
\[
        B^{(j)}=\{(y,P_jx):y\in Y,\ x\in D_y\}.
\]
Use \namedref{Lemma}{smoothing} with $V=W_j$ and random point $(y,P_jX)$.
Its mean $a_j=(\bar y,P_j\E X)$ is interior since the law has
full support on $B^{(j)}$. Indeed the original density is positive
on the whole transformed body, where $X=Z$.

For $v\in W_j$, apply \eqref{eq:gaussibp} at fixed $y$ to
$f_y(x)=f(y,P_jx)$ and then average over $y$. The chain rule gives
\eqref{ibp} with matrix $A_j=P_j A|_{W_j}$ and vector $2\pi P_jR$.
Since $0\preceq A_j\preceq I$ and $\E A_j\succeq\delta_j I$ on
$W_j$, we have
\[
  \E\|(I-A_j)v\|^2\le \E\ip v{(I-A_j)v}
              \le(1-\delta_j)\|v\|^2,\qquad
  \E\ip v{2\pi R}^2\le2\pi\|v\|^2 .
\]
This is the reason to test the derivative on the whole subspace
$W_j$, even though the eventual covering is only in $H$.

Let $L_j=P_H(S\cap W_{j-1}^\perp)$. Its dual in $H$ is
$H\cap P_{W_{j-1}^\perp}S^*$, so $\tau(L_j^*)\ge b_{j-1}$.
Taking $r=(1-\delta_j)^{1/3}$ in \namedref{Lemma}{smoothing}, and using
$1-r\ge\delta_j/3$, we obtain
\[
   \mu\big(L_j,(B^{(j)}-a_j)\cap H\big)
       \le \frac{\sqrt{2\pi}}{(1-r)^{3/2}b_{j-1}}
       \le c_j,\qquad c_j=\frac{14}{\delta_j^{3/2}b_{j-1}} .
\]

It remains to combine these covers. Put $B_*=D_{\bar y}-\E X$.
The sections above are $P_H(B_*\cap W_{j-1}^\perp)$ for
this same $B_*$. Given a target in $E$, correct its components in
increasing order of $j$. At step $j$, write the $H$-component of
the residual as a point of $L_j$ plus a point of the scaled section.
Lift the two points to $S\cap W_{j-1}^\perp$ and
$c_j B_*\cap W_{j-1}^\perp$ and subtract them. This leaves all
previously corrected components zero. The body points sum to
a point of $(\sum_j c_j)B_*$ by convexity, where only strict
inclusions are used. Translating back and applying $T^{-1}$
gives the claimed covering radius.
\end{proof}

\section{Implementation with a separation oracle}\label{sec:bits}

We use exact separation on sections of the original set.
Approximate distance tests suffice for the projections needed in
enumeration and integration.

\subsection{Finding an inner ball or a single lattice layer}\label{sec:box}
Query the original oracle after the change of basis in
\namedref{Section}{sec:tree} and restrict its separating functional
to $A$. If the functional is constant there, the section is empty.
The following version of \cite[Lemma~60]{RR} bounds both the
radius and the integer normal in terms of the root data alone.

\begin{lemma}\label{thin}
Let $A$ be a rational affine space of positive dimension and let $K\subseteq A\cap R_0B_2^n$
be the current section. Put
\[
 Q=(2^{n+5}R_0)^{n+1},\qquad w=(16Q)^{-1},\qquad
 r_0=w/(n+1)^2 .
\]
In polynomial time one can certify emptiness, find a relative ball
in $K$ of radius $r_0$, or find $a\in\Z^n$, $k\in\Z$ such that
\[
 \|a\|\le3Q,\qquad K\cap\Z^n\subseteq\{x\in A:\ip ax=k\},
\]
where the displayed hyperplane is proper in $A$.
\end{lemma}

\begin{proof}
Write $V=A-A$ and $m=\dim V$. Work about the projection of zero
onto $A$, using an orthogonal rational basis of $V$ with lengths
in $[1,2]$, obtained by Gram--Schmidt and dyadic scaling.
The coordinate outer radius is at most $R_0$.
Ellipsoid rounding \cite[Theorem~2.5.10]{Dad12} gives an outer
ellipsoid $c+\mathcal E$ in $A$ with either coordinate volume at
most $(w/(2n))^m$ or
\[
                  c+(n+1)^{-2}\mathcal E\subseteq K .
\]
Even if $K$ is empty or lower-dimensional, cutting continues until
the volume threshold is reached.

Test whether $\mathcal E$ contains the radius-$w$ ball of $V$.
If so, its coordinate image contains a ball of radius $w/2$,
hence a cube of side $w/\sqrt m$. This rules out the small-volume
alternative and gives the required inner ball.
Otherwise find a rational $v\in V$, $1\le\|v\|\le2$, with
\[
                  |\ip v{x-c}|\le 2w\qquad(x\in K).
\]
Indeed the squared support function of the centered ellipsoid is
a rational quadratic form on $V$. Subtract $w^2\|v\|^2$, find a
negative direction by symmetric elimination and rescale dyadically.

To obtain a short integer normal in the original coordinates, apply
LLL \cite{LLL} to the lattice
\[
 \{(a-qv,q/Q):a\in\Z^n,\ q\in\Z\}\subseteq\R^{n+1}.
\]
Its determinant is $1/Q$. The first reduced vector has length at
most $2^{n/4}Q^{-1/(n+1)}\le1/(32R_0)$. Thus $q\ne0$, and after
changing sign we have $1\le q\le Q$. In particular $\|a\|\le3Q$
and $a$ does not vanish on $V$. For every $x\in K$,
\[
 |\ip ax-q\ip vc|\le R_0\|a-qv\|+2qw
              \le 1/32+1/8<1/2 .
\]
Take $k$ to be a nearest integer to $q\ip vc$. Every integer point
of the section lies on this layer.
\end{proof}

\subsection{Affine lattices and projections}\label{sec:affine}
Store the current ambient direction lattice $L_0$ and the hidden
lattice $\Lambda$ as primitive sublattices of $\Z^n$. All kernels
are rational and all the enumerated affine values have lattice
lifts. Recompute bases and representatives by integer normal forms.
To bound the bit length of $(\det L_0)^2$, consider a branch
of rank $d$ with new lattice $L'_0$. We may use orthogonal
projection off $\spn L'_0$, since changing coordinates preserves
maximal translated occupancy and normalized volume.
For this projection the lattice has determinant $\det L_0/\det L'_0$.
The projected body contains a $d$-ball of radius $r_0$. Its normalized
volume is at most the maximum translated occupancy by averaging over
a fundamental domain. Hence
\[
     \det L'_0\le \det L_0(C\sqrt n/r_0)^d C^d\Phi .
\]
Here and below $\Phi\le2^{O(n)}$ by the tree estimate.
Enlarging the projection leaves $L_0$ unchanged. For a restriction
by \namedref{Lemma}{thin} we have instead
\[
       \det(L_0\cap a^\perp)\le\|a\|\det L_0\le3Q\det L_0 .
\]
Indeed $\ip a{L_0}$ is a nonzero subgroup of $\Z$, and its positive
generator divided by the norm of the restricted normal is the layer
spacing. There are at most $n$ dimension drops on a path.

Since $T$ has least singular value at least $\sigma$ and
$\tau((T\Lambda)^*)\ge1$, we have $\det(T\Lambda)\le1$.
Using $\det\Lambda\ge1$ gives $\det\Lambda,\|T\|\le\sigma^{-n}$.
Within a layer restriction, before \namedref{Lemma}{cut}, the
same spacing argument bounds the growth of $\det\Lambda$ by
$3Q$, and $\|T\|$ cannot increase.

For a primitive integer
lattice every maximal minor of a basis is bounded by its determinant.
Put an invertible row block in column Hermite form, and use ratios
of minors to recover the other rows. This yields bases of polynomial
bit length. For a primitive sublattice inside a given rational lattice,
first use basis coordinates, losing at most a power of the inverse
least singular value of that basis. This justifies the intermediate
basis bound in \namedref{Lemma}{cut}. The orthogonal offset of an
affine space that passes the radius test is at most $R_0$. Its
denominators divide a Gram determinant since it is the projection
of an integer point. Reduce a lattice lift modulo the direction
basis. Even a candidate outside the projection has polynomial bit
length before the radius test. In the rational coordinates of
\namedref{Section}{sec:enum} it is within $O(\sqrt n)$ of the
projected body and shares a common denominator with the projected
lattice basis and shift.
We discard a space missing the root ball before proceeding. We use orthogonal
complements for the visible quotient, so temporary changes of
visible coordinates need never be composed.

\subsection{Metrics}\label{sec:metric}
Store the rational Gram matrix $G=T^\top T$ in the original ambient
space, zero on $E^\perp$. Orthogonal quotient calculations can use a
rational basis with its Gram matrix. For instance, a covector $\ell$
on $E$ in original coordinates corresponds to $T^{-\top}\ell$ in
metric coordinates, and its squared norm is $\ell^\top G^{-1}\ell$
on $E$. Thus the subspaces for the dual tests and their annihilators
are given exactly in rational coordinates.

Given a rational $u\in E$ with $v=Tu/\|Tu\|$ in the selected
subspace, the stretch in the algorithm is implemented by
\[
        G_1=G+\big((1+q)^2-1\big)\frac{Gu u^\top G}{u^\top G u}.
\]
Round outward on $E$ so
$G_1\preceq G'\preceq(1+q^2/n)G_1$ there. One may round symmetric
entries to the coarsest dyadic grid of mesh
$\xi\le q^2\sigma^2/(4n^2)$,
add $n\xi I$ and project back to $E$. This has polynomial bit
length. By polar decomposition this adds a stretch with log
determinant at most $q^2/2$. It can only increase the lattice
quantities \eqref{price} and increases $h$ by at most $e^{q^2/2}$
pointwise, by a change of variables. Thus the $O(s^2)$ slack in
\eqref{finite} suffices. On making coordinates visible restrict $G$
by orthogonal projection onto the smaller hidden space. Consecutive
restrictions of a fixed matrix collapse to the last restriction,
so these operations do not cause iterated encoding growth.

\subsection{Computing with projections}\label{sec:proj}
Suppose $C$ has a separation oracle and known inner and outer
balls. For its image under a rational affine map $P$ of full row
rank we need only the following test. For a closed rational cube $Q$ we can approximate
\[
       \dist(PC,Q)=\min_{x\in C}\dist(Px,Q)
\]
to additive error $\xi>0$ in time polynomial in the data and
$\log(2+1/\xi)$. Indeed, the objective is convex with Lipschitz
constant at most the norm of the linear part of $P$. Clipping
coordinates to the intervals of $Q$ evaluates the distance to any
precision. Apply the ellipsoid method \cite[Theorem~2.5.9]{Dad12}.
In particular, given $\alpha\ge0$ and $\beta>0$, we can accept every
cube at distance at most $\alpha$ and reject every cube at distance
greater than $\alpha+\beta$, by taking $\xi=\beta/4$ and comparing
with $\alpha+\beta/2$.

\smallskip\noindent\emph{Moments in the image.}
On $PC$ we use the law with density proportional to $e^\ell$ for
a rational linear form with $|\ell|\le N$. For failure probability
$\eta$, we estimate its mean and covariance to error $\eps$ in time
polynomial in the data, $N$, $1/\eps$ and $\log(1/\eta)$. In every
direction the mean error is at most $\eps$ standard deviations and
the covariance error is relative in the positive semidefinite order.

We adapt the proof of \cite[Lemmas~B.1--B.3]{AC} from rational
polytopes to oracle inputs. Append the simplex
\[
       w\in\R^k_{\ge0},\qquad
       \sum_i w_i\le1+\ell(Px)/k,\qquad
       k=\lceil 2N+100N^2/\eps\rceil+\dim C+3 .
\]
Project by $(x,w)\mapsto(Px,w)$. The marginal of the uniform law
on the image has density proportional to $(1+\ell/k)^k$, within
a factor $e^{O(\eps)}$ of the desired density. This gives the stated
errors up to a constant by Cauchy--Schwarz for the mean and by
minimizing squared deviations over centers for each variance.
Reduce the input tolerance by a constant factor.

Before projection the enlarged set has exact separation and explicit
ball bounds, since the simplex height is between $1/2$ and $3/2$.
Round it by \cite[Theorem~2.5.10]{Dad12} with a volume threshold
below that of its inner ball. Projecting the concentric ellipsoids
preserves their ratio, polynomial in the output dimension since
$k\ge\dim C$. Rational $LDL^\top$ factorization with approximate
square roots now puts the image between the unit ball and a ball
of polynomial radius. The grid walk of
\cite[Lemma~B.1]{AC} only needs a deterministic test accepting
cubes within its inner distance and rejecting those beyond its outer
distance. The test above supplies exactly these inclusions, also
after the affine rescaling. The mixing and moment estimates in
\cite[Lemmas~B.1 and~B.3]{AC} then apply unchanged.

\subsection{Enumerating a branch}\label{sec:enum}
As in \cite[Theorem~5.2.6]{Dad12}, we may list extra candidates
provided we include every point of $b'+\Delta$ in $B=P_HY$.
We implement this using the cube test above.

Put the covariance of the \emph{uniform} law on $B$ between $I/2$
and $2I$ by \namedref{Section}{sec:proj}, transforming the affine
lattice along with it. This leaves $G(\Delta,B)$ unchanged. Write
$m$ for the centroid of $B$. By \namedref{Lemma}{density-bound}
and Markov's inequality,
\[
 U=B\cap(m+2\sqrt d\,B_2^d),\qquad
 \vol_d(U)\ge\tfrac12\vol_d(B)\ge c^d .
\]
Starting at a unit grid cube containing the image of a known inner
point, explore neighboring cubes sharing a face. Keep a cube if it
passes the test with $\alpha=0$, $\beta=1$, and continue only from
kept cubes. All closed cubes meeting $B$ are reached. Indeed,
follow a segment in $B$, crossing simultaneous grid faces one at
a time through cubes sharing the crossing point.

Only $C^d$ cubes are kept. A maximal $4\sqrt d$-separated subset
of $B$ has at most $2^{d+1}$ points, since the corresponding
translates of $U-m$ have disjoint interiors in $2B-m$.
The balls of radius $4\sqrt d$ about these points cover $B$.
Every kept cube lies in one of the concentric balls of radius
$6\sqrt d$, each of volume at most $C^d$.

Enumerate the affine lattice in the circumball of each kept cube,
discarding duplicates. Any such ball contains at most
$C^d G(\Delta,B)$ points. Indeed, for a point $p$ in the ball, the
shifts $z$ for which $p\in z+(U-m)$ have volume at least $c^d$.
All these shifts lie in the ball of radius $3\sqrt d$ about the
cube center, and at each shift at most $G(\Delta,B)$ points are
counted. Integrate over the shifts.

For completeness, a ball can be enumerated using Euclidean
closest vector \cite{MV}. Start at a closest lattice point to its
center, stopping if it lies outside. Search inside the ball using
as steps both signs of a shortest representative of each coset of
$2\Delta$ in $\Delta$, found by closest vector. To see connectivity,
take distinct points $x,y$ in the ball and let $v$ represent
$x-y$ modulo $2\Delta$. If they are not adjacent, at least one of
$(x+y\pm v)/2$ lies in the ball by the parallelogram identity and
$\|v\|\le\|x-y\|$. It belongs to the affine lattice and is strictly
closer to both endpoints than they are to each other. Induct on
the distance. Thus the cost per branch, including the cube search,
is $2^{O(d)}G(\Delta,B)\poly(L,\log(1/\eta))$, hence
$2^{O(n)}\poly(L,\log(1/\eta))$ by \eqref{occupancy}.

\subsection{Estimating the covariance and the derivative}
We need constant relative accuracy for the covariance of $y$ and
operator error $\delta_J/8$ for $M$.

\smallskip\noindent\emph{Encoding a derivative as a mean.}
If $E=0$, use uniform moments of the visible body directly.
Otherwise let $v=Tu/\|Tu\|$ for a nonzero rational $u\in E$.
Use $Q_t$ from \namedref{Section}{sec:stretch} with
$D_y=TK_y$ and introduce one variable $t\in[0,b]$, $0<b\le1/2$.
In the joint law of $(y,z,t)$ proportional to $e^{-Q_t}$, integrate
\eqref{ratio} against $1$ and $t/b$ on $[0,b]$ and divide. This gives
\begin{equation}\label{probe}
       \E[t/b]=\tfrac12-\tfrac b{24}(1-v^\top Mv)+O(b^2).
\end{equation}
Take $b=c\delta_J/n$ for a sufficiently small absolute rational $c$.
Accuracy $O(b^2)$ for the mean gives accuracy $O(b)$ for the
quadratic form. The visible covariance uses just $Q_0$, omitting $t$.

\smallskip\noindent\emph{Realizing the density.}
The identity $\int_{Q_t}^\infty e^{-r}\,dr=e^{-Q_t}$ reduces the
problem to the linear tilt in \namedref{Section}{sec:proj}. We
truncate at $N=\lceil Cn/\eps\rceil$ with $\eps$ a small constant
times $b^2$. Use an orthogonal rational basis for the metric $G$,
starting along $u$, with squared lengths $g_i\in[1,4]$ by
Gram--Schmidt and dyadic scaling. In the corresponding metric
coordinates choose rational $(1-\eps/(2N))\pi\le\rho\le\pi$ and impose
\[
       x\in D_y,\qquad 0\le t\le b,\qquad
       \rho\left(\frac{g_1(z_1-x_1)^2}{1-t}
                  +\sum_{i>1}g_i(z_i-x_i)^2\right)\le r\le N .
\]
The first constraint uses the section oracle in rational coordinates.
After checking the interval for $t$, a violated convex inequality
gives a rational separating tangent. For an inner point,
take $(y,x)$ at the transformed inner center, $z=x$, $t=b/2$ and
$r=1$. The minimum of the transformed inner radius, $b/4$ and
$1/32$ is an inner radius. The outer bound follows from the
transformed outer ball and $\|z-x\|\le\sqrt{N/\rho}$. For the
visible covariance omit $t$ and set it to zero.

Project out $x$ \emph{before} integrating. This takes the minimum
over the fiber, so the lower endpoint for $r$ is
$\widetilde Q_t=(\rho/\pi)Q_t$. Under the tilt $e^{-r}$ the
unnormalized marginal in $(y,z,t)$ is
$(e^{-\widetilde Q_t}-e^{-N})_+$. It is at most $e^\eps e^{-Q_t}$
everywhere, since $\widetilde Q_t\le N$ implies
$Q_t-\widetilde Q_t\le\eps$. It is at least
$(1-e^{-N/2})e^{-Q_t}$ when $Q_t\le N/2$.

For fixed $y,t$, change coordinates by $(I-tvv^\top)^{-1/2}$.
Under the exact conditional density proportional to $e^{-Q_t}$,
the variable $Q_t$ is now $\pi$ times the squared nearest-point
residual for a transformed fiber. The identity $M=I-2\pi\E RR^\top
\succeq0$ for that fiber gives $\E[Q_t\mid y,t]\le n/2$. Markov's
inequality bounds the discarded probability by $n/N$. Integrating
in $z$ therefore gives relative error $O(\eps)$ uniformly in $(y,t)$.

This changes the mean of $t/b\in[0,1]$ by $O(\eps)$, including the
moment routine's error. Omitting $t$ gives the same relative accuracy
for visible covariance, since directional variance is the infimum
of the expected squared deviation over all centers. 

\smallskip\noindent\emph{Rational directions.}
Take an orthogonal rational basis $u_i$ of squared lengths in $[1,4]$
in the metric $G$ of \namedref{Section}{sec:metric}. Use probes in the
directions $Tu_i$ and $T(u_i+u_j)$. The corresponding projectors
are rational in these coordinates, since only squared norms enter.
Multiply the estimates by the respective squared lengths and
polarize. An entrywise error $O(b)$ gives operator error $O(nb)$,
at most $\delta_J/8$ by the choice of $c$. In the preimage of
$W_j$, test the estimated form against $(3\delta_j/2)G$ by rational
symmetric elimination. A negative direction gives the required
rational vector for stretching. Otherwise the inequality on $W_j$
holds. The visible covariance can be put between $I/2$ and $2I$
by rational $LDL^\top$ factorization of its estimate followed by
approximate scalar square roots. All precisions and lift sizes are
polynomial in the input length.

\subsection{Recovering a point and bounding the error}\label{sec:findpoint}
\begin{proof}[Completion of the proof of \namedref{Theorem}{main}]
A covering can certify feasibility without producing a point.
After a positive decision, binary search in $[-R_0,R_0]$ for the
least integer $k$ preserving feasibility under $x_1\le k$. Fix
$x_1=k$ and repeat with the remaining coordinates. The new halfspaces
and equations have exact separation oracles, and the procedure
allows empty and lower-dimensional sections. After
$O(n\log(2R_0))$ decisions, check the candidate $Bx$ with the
original oracle.

The tree and encoding bounds give $N_*=2^{O(n)}\poly(L)$ as an
upper bound on the total number of randomized calls during search,
counting an invocation of \namedref{Proposition}{dsp} as one call.
Use fresh randomness and failure probability $1/(4N_*)$ per call.
Cap all counts, bit lengths and work at the bounds for successful
runs, returning no witness if a cap is exceeded. Until the first
error each call satisfies its hypotheses, so a union bound gives
error at most $1/4$. Since $\log N_*=\poly(L)$, one run takes
$2^{O(n)}\poly(L)$ time.

Return the first verified witness in $\lceil\log_4(1/\delta)\rceil$
independent runs, or report emptiness. This misses a feasible point
with probability at most $\delta$.
\end{proof}

\subsection{Integer linear programming}\label{sec:ilp}
\begin{proof}[Proof of \namedref{Corollary}{cor:ilp}]
Clear denominators. To bound the variables, temporarily split each
into the difference of two nonnegative variables. The lifted polyhedron
is pointed. If nonempty it is the convex hull of its vertices plus the
cone of its extreme rays. If $H\ge1$ bounds the absolute entries and
right sides, Cramer's rule bounds vertex coordinates and integral ray
generators by $D=(2n)!\,H^{2n}$.

Write a lifted integer point as $v+\sum_i t_i r_i$ with $v$ in the
convex hull, $t_i\ge0$ and at most $2n$ integral rays by conic
Carath\'eodory. Subtracting $\sum_i\lfloor t_i\rfloor r_i$ leaves
a feasible integer point. Its lifted coordinates lie in $[0,(2n+1)D]$.
If the objective is bounded above, each ray has nonpositive
objective, so the subtraction preserves or improves the value.

Apply \namedref{Theorem}{main} to the original inequalities in the
box $[-(2n+1)D,(2n+1)D]^n$ with the identity lattice basis. A violated
row separates, and the radius has polynomial bit length. If feasible,
test $Ad\le0$, $c^\top d\ge1$ by linear programming without the box.
A rational solution scales to an integral improving direction.
Otherwise the objective is bounded and the box preserves the optimum.
Binary search on integral objective values in the box, adding a
single objective inequality to each query. Keep the witness at the
optimal threshold. Dividing the error budget among polynomially
many calls of polynomial input length gives the result.
\end{proof}

\section{The covering theorem for averages}\label{sec:proof}

Take $L$ and $(D_i,g_i)_{i=1}^q$ as in \namedref{Theorem}{thm:energy},
with $n\ge1$. Put $D=\av_i D_i$ and fix $T>2$. Our goal is $L+TD=\R^n$.
We can assume each $g_i$ is positive in $D_i^\circ$. Add a small
multiple of the distance to the complement of $D_i$ and renormalize
in $L^2$. The energies converge, so a common dilation by $1+o(1)$
restores the matrix inequality. Both this approximation and the
limit $T\downarrow2$ pass to coverings by compactness and discreteness.

Multiplication of polynomials adds exponents. If the $i$th factor
has exponents in $L\cap mD_i$, the product has exponents in
$L\cap mqD$. We will choose factors whose vanishing forces a lattice
point in every translate of $TD$.

We adapt the minimization and variation in tangent directions from
work on Fujita's freeness conjecture \cite{Fu,OAI}. There are two
parts to the proof. Here we turn covering into a minimization problem
with one common test for all $q$ bodies. In \namedref{Section}{sec:loss}
we rule out positive-dimensional minimizers by bounding the same
loss of rank from above and below. All polynomial constructions are
for the existence proof only.

\subsection{Tests of vanishing}\label{sec:tests}
Choose a basis $b_1,\ldots,b_n$ of $L$. On the complex torus
$\T=(\C^*)^n$ write
\[
       z^u=z_1^{k_1}\cdots z_n^{k_n}
            \quad\text{when}\quad u=\sum_i k_i b_i .
\]
We call $z^u$ a \emph{character} of frequency $u$. The support of a Laurent polynomial is its set of exponents in $L$.
For finite $E\subset L$, put $V(E)=\spn_\C\{z^u:u\in E\}$.

In one complex variable, a function vanishing to order $k$ near
zero has size comparable to $r^k$ on a circle of small radius $r$.
In several variables we let the coordinates shrink at different
rates. We also allow local changes of variables. The following
definition records the effect on both the function and the volume.

A \emph{test} consists of a holomorphic map $\pi$ from a polydisk
about $0\in\C^n$ to $\T$ and nonnegative real weights
$\gamma_1,\ldots,\gamma_n$. We require that the complex Jacobian
determinant have the form $J_\pi(x)=x^\alpha U(x)$, where
$U$ is nowhere zero, and that the number of regular preimages of
each point be bounded by a constant depending on the map.
We may always shrink the polydisk. The test gives an \emph{order}
$v$ and a \emph{cost} $A(v)$ by the formulas
\[
   v(F)=\min_{c_\nu\ne0}\ip\gamma\nu
       \quad\text{if }F\circ\pi=\sum_\nu c_\nu x^\nu,\qquad
   A(v)=\sum_i(1+\alpha_i)\gamma_i .
\]
A nonzero $F$ cannot vanish identically on the image of the chart,
since the Jacobian is nonzero on an open set. We use $v$ to denote
the test itself as well, and set $v(0)=+\infty$.
Scaling a test means scaling its weights.
At radii $|x_i|\asymp e^{-t\gamma_i}$, the size of $F\circ\pi$
is $O(e^{-tv(F)})$. The volume of a product of annuli, including
the factor $|J_\pi|^2$, is of order $e^{-2tA(v)}$.

The coordinates of weight zero are \emph{free}. Set all other
coordinates to zero to obtain the \emph{free face}. We call the
maximum rank of $\pi$ on this face, with derivatives taken along
the face, the \emph{dimension} of the test. A test of dimension
zero maps the face to a single point. For example, in ordinary
local coordinates about a point of $\T$, weights $(1,0,\ldots,0)$
measure vanishing along a hypersurface and give dimension $n-1$.
Weights $(1,\ldots,1)$ give ordinary order at a point and dimension
zero. The zero test, with all weights zero, has dimension $n$.

Expanding first in the positive-weight variables, with holomorphic
coefficients in the others, shows that orders add on products and
that $v(F+G)\ge\min(v(F),v(G))$. Every character $z^u$ has order
zero. We will also use the elementary degree bound
\begin{equation}\label{eq:degree}
       v(F)\le k A(v)\quad\text{if a character times $F$ is
       an ordinary polynomial of degree $k$.}
\end{equation}
Indeed a derivative in a source coordinate loses at most its weight.
By the chain rule and the adjugate formula, a target derivative
loses at most $\max_i\gamma_i+\ip\gamma\alpha\le A(v)$, where the
second term accounts for dividing by $J_\pi$. Differentiate the
ordinary polynomial $k$ times to obtain a nonzero constant.

\subsection{A criterion for a covering}
At any scale $m>0$, take nonzero Laurent polynomials $F_1,\ldots,F_N$
supported in $L\cap mD$. Write
\[
           h_i(v)=\frac{T}{m}v(F_i)-A(v).
\]
This compares the decay of $|F_i|^{T/m}$ with the volume cost of the
test. The following two facts about tests are proved in
\namedref{Appendix}{app:charts}.

\begin{lemma}[Vanishing criterion]\label{lem:pairs}
Suppose the $F_i$ span a character and there are $c_i>0$ such that
\[
                      \sum_{i=1}^N c_i e^{-h_i(v)}
\]
attains its minimum over all tests and every minimizer has dimension
zero. Then $L+TD=\R^n$.
\end{lemma}

Here is the idea behind the criterion. A minimizer gives a weight
whose reciprocal fails to be locally integrable at an isolated point.
A weighted $\dbar$ estimate produces a holomorphic function taking
value one there. Its growth forces every nonzero Laurent coefficient
to have frequency in a prescribed translate of $TD$, up to an
arbitrarily small enlargement. The second fact lets us take a
minimum even when the polynomials vary.

\begin{lemma}[Bounded lists]\label{lem:compact}
For any family of lists $(F_1,\ldots,F_N)$ of nonzero Laurent
polynomials with fixed length and bounded degrees after clearing
Laurent powers, there is a compact set of vectors of the form
$(v(F_1),\ldots,v(F_N))$ realized by cost-one tests and lists
in the family. Every cost-one order vector from the family is
bounded coordinatewise by some vector in this compact set.
\end{lemma}

\subsection{A weighted rank}\label{sec:opt}
For a fixed test, we can choose the best list of polynomials spanning
a given frequency space. The resulting quantity behaves like rank
and has a useful extension to weighted frequencies.

For a finite set $E\subset L$ define
\[
      R_v(E)=\min_{\mathcal B\text{ basis of }V(E)}
                          \sum_{F\in\mathcal B}e^{-Tv(F)/m}.
\]
For the zero test this is $|E|$. In general a polynomial of high
order contributes little to the sum. To minimize it, choose a basis
adapted to the nested spaces $\{F\in V(E):v(F)>t\}$. Such a basis
simultaneously maximizes the number of its elements of order $>t$
for every $t$. There are only finitely many distinct spaces since
they are nested and $V(E)$ has finite dimension.

The useful property of $R_v$ is \emph{diminishing returns}. Adding
a frequency to a larger set gives a smaller or equal increase in
rank. Indeed, let $r_t(E)$ be the rank of the characters from $E$
modulo the space of all Laurent polynomials of order $>t$. From
an adapted basis,
\[
        R_v(E)=\int_0^\infty r_t(E)\,\frac{T}{m}e^{-Tt/m}\,\dd t .
\]
For each $t$ the rank increment is zero or one and cannot increase
with the set. Thus the increments of $R_v$ lie in $[0,1]$ and have
the same monotonicity.

For nonnegative finitely supported weights $w$ on $L$, put
\[
      E_s(w)=\{u:w_u\ge s\},\qquad
      Z_v(w)=\int_0^\infty R_v(E_s(w))\,\dd s .
\]
Only levels $s>0$ matter. Translating the frequency set preserves
$R_v$ since multiplying by a character preserves orders. The same
invariance holds for $Z_v$.

\begin{lemma}[Greedy marginal weights]\label{lem:greedy}
List the positive weights in decreasing order, breaking ties
arbitrarily. Give frequency $u$ the increment
$l_u=R_v(E\cup\{u\})-R_v(E)$, with $E$ the preceding frequencies.
Put $l_u=0$ off the support. Then
\[
     Z_v(w)=\sum_u l_u w_u,\qquad
     Z_v(w')\ge\sum_u l_u w'_u\quad\text{for every }w'\ge0 .
\]
\end{lemma}
\begin{proof}
For any set $B$, add the elements of $B$ in the same order,
placing those outside the support last. By diminishing returns
$\sum_{u\in B}l_u\le R_v(B)$, with equality at each positive level
of $w$. Integrate over the level sets of $w'$ and of $w$.
\end{proof}

\subsection{One test for all bodies}
Sample the functions on the lattice grid. Put
\[
 g_{iu}=g_i(u/m),\quad I_i=\{u\in L:g_{iu}>0\},\quad
 R_i=\sum_{u\in I_i} g_{iu}^2,\quad
 \sigma_{iu}=\frac{g_{iu}^2}{R_i}.
\]
The Riemann sums give $R_i\det L/m^n\to1$. Take $m$ large enough
that all $I_i$ are nonempty. For each $i$ choose an array $w_i$
positive precisely on $I_i$ and zero elsewhere. Minimize
\begin{equation}\label{eq:objective}
       A(v)+\av_i\left(\log Z_v(w_i)
                     -\sum_{u\in I_i}\sigma_{iu}\log w_{iu}\right)
\end{equation}
over all tests $v$ and all such arrays. We want the contribution
of frequency $u$ to be proportional to $g_{iu}^2$. The last term
will enforce this even though the greedy increments depend on $v$.

\begin{proposition}[Dimension of the minimizers]\label{prop:point}
For all sufficiently large $m$, the minimum in \eqref{eq:objective}
is attained and every minimizing test has dimension zero.
\end{proposition}

\begin{proof}[Why this proves \namedref{Theorem}{thm:energy}]
Fix a minimizing test $v_*$ and its arrays. For each $i$ and
each distinct nonempty level set of $w_i$, take a basis attaining
its rank $R_{v_*}$. List its members with repetitions and give
each member the coefficient $c_F$ equal to the length of the
interval of levels on which its basis is used. Thus
\[
     B_i(v)=\sum_{F\text{ in list }i} c_F e^{-Tv(F)/m}
                 \ge Z_v(w_i),
                 \qquad B_i(v_*)=Z_{v_*}(w_i).
\]
Holding the arrays fixed in \eqref{eq:objective} shows that
$A(v)+\av_i\log B_i(v)$ is minimized at $v_*$ and every minimizer
has dimension zero.

Form all products $F_1\cdots F_q$ with one member from each list.
Their supports lie in $mqD$, and they span a character because
each list does. The logarithm of the objective in
\namedref{Lemma}{lem:pairs} for these products at scale $mq$, with the
product coefficients, is exactly
\[
     A(v)+\log\prod_{i=1}^q B_i(v/q)
          =q\left(A(v/q)+\av_i\log B_i(v/q)\right).
\]
Here we used additivity of orders on products. Scaling a test
preserves dimension, so the lemma gives $L+TD=\R^n$.
\end{proof}

\subsection{Existence and bounded cost}
We first prove attainment in \namedref{Proposition}{prop:point}. Constants
in this argument and the next section may depend on the fixed bodies,
functions, lattice, dimension and $T$, but are independent of $m$.

The objective is unchanged by rescaling any array. Normalize
$\sum_u w_{iu}=1$ for each $i$. Compare with the zero test and
$w_i=\sigma_i$. We need only consider
\begin{equation}\label{eq:compare}
 A(v)+\av_i\left(\log Z_v(w_i)+
       \sum_{u\in I_i}\sigma_{iu}\log(\sigma_{iu}/w_{iu})\right)\le0 .
\end{equation}
Each sum over $u$ is nonnegative by Jensen's inequality.

For every $i$ we claim that $Z_v(w_i)\ge c(1+A(v))^{-n}$ with
$c>0$ independent of $m$. Fix $i$ and omit its index.
Partition $mD_i$ into at most $C(1+A(v))^n$ cells of diameter
at most $m/(1+A(v))$. At any level $E=E_s(w)$, take its largest
part $E'$ in one cell. Subtracting the minimum in each lattice
coordinate turns all the characters of $E'$ into ordinary monomials
of degree at most $C_Lm/(1+A(v))$. By \eqref{eq:degree} every
nonzero polynomial of $V(E')$ has order at most $C_Lm$. Thus
\[
      R_v(E)\ge R_v(E')\ge e^{-TC_L}|E'|
                          \ge c(1+A(v))^{-n}|E|.
\]
Integrating proves the claim. Now \eqref{eq:compare} gives
$A(v)\le n\log(1+A(v))-\log c$, so the costs stay bounded
independently of $m$. For fixed $m$ this also bounds each relative entropy,
keeping every positive weight away from zero.

It remains to justify compactness in $v$. Fix in each body an ordering
$w_{u_1}\ge\cdots\ge w_{u_N}>0$ and write $w_{u_{N+1}}=0$.
The coefficients of the successive prefix ranks in $Z_v(w)$ are
$w_{u_i}-w_{u_{i+1}}$. Minimize simultaneously over a basis for
each prefix, inserting the sum of exponentials for its rank.
For fixed $m$, the joint list of all these bases has bounded length
and degrees. Increasing all their orders at the same cost can
only decrease the objective. \namedref{Lemma}{lem:compact} therefore
lets us restrict the orders to the product of a bounded closed
cost interval and a compact set of normalized order vectors,
with all orders zero at zero cost. Every vector so obtained is
realized by one common test and a joint list of bases. We are minimizing a
continuous function on a compact set, and there are finitely many
orderings. This proves attainment.

\section{Two bounds on the loss of rank}\label{sec:loss}

Suppose that for arbitrarily large $m$ there is a minimizing test
of positive dimension. Pass to a sequence along which the dimension
has a fixed value $d\ge1$. We will lower the weights slightly,
replacing each by its minimum over nearby frequencies. We bound the resulting loss of weighted rank in two ways.

The functions $g_i$ control how rapidly the weights change. The
average energy bound will limit the first-order loss to $2d$, up
to an arbitrarily small error. On the other hand, the $d$ directions
in which the test varies supply many independent polynomials.
Restoring the original weights allows us to multiply by these
polynomials. We will see that this forces a first-order loss of at
least $Td$, contradicting $T>2$.

\subsection{The balance equation}
Rescale each array so $Z_v(w_i)=R_i$. We first work with one
body at a time. In the next few paragraphs write $g,w,R,\sigma,I_m$
for $g_i,w_i,R_i,\sigma_i,I_i$. The estimates are uniform in $m$
and we take subsequences simultaneously for the finite list of bodies.

There is a convex combination $l$ of the greedy marginal vectors
from \namedref{Lemma}{lem:greedy} such that
\begin{equation}\label{eq:balance}
             l_u w_u=g_u^2,\qquad c\le l_u\le1\quad(u\in I_m)
\end{equation}
for a fixed $c>0$. To see the equality, vary one array alone, changing $w_u$ to
$w_u e^{t b_u}$. The right derivative of $\log Z_v$ at zero is
$\max_l\sum_u l_u w_u b_u/R$, with $l$ ranging over the greedy
vectors for $w$. Indeed, breaking each tie by decreasing $b_u$
gives this derivative, while the supporting inequality in
\namedref{Lemma}{lem:greedy} bounds every other value by it.
If $\sigma$ lay outside the convex hull of $(l_u w_u/R)_u$,
strict separation would give $b$ with
\[
               \max_l\sum_u (l_u w_u/R-\sigma_u)b_u<0 .
\]
This would make the right derivative of \eqref{eq:objective}
negative, contradicting minimality. For the lower
bound, all nonzero elements of $V(I_m)$ have order at most $Cm$
by bounded cost and \eqref{eq:degree}. In the integral defining
$R_v$, every character contributes a full increment of one above
this threshold. Take $l=0$ outside $I_m$.

The key estimates become simpler upon taking square roots. Regard
the arrays as functions on the grid $L/m$ and write
\[
                a=\sqrt w,\qquad p=\sqrt l,\qquad pa=g
                         \quad\text{on }L/m .
\]
A prime denotes translation by a grid vector $h$, so
$a'(x)=a(x+h)$. Translation invariance makes $l'$ a convex
combination of greedy marginals at $w'$.

\begin{lemma}[Translation estimates]\label{lem:diff}
For every grid shift $h$,
\begin{align}
   \norm{a-a'}_\infty
       &\le c^{-1/2}\norm{g-g'}_\infty ,\label{eq:lipschitz}\\
   \norm{(p+p')(a-a')}_{\ell^2}
       &\le 2\norm{g-g'}_{\ell^2} .\label{eq:diff}
\end{align}
\end{lemma}
\begin{proof}
For \eqref{eq:lipschitz}, assume $\Delta=\max(a-a')>0$. Among
the maximizers take the set $S$ with largest common value $a=b$.
Then $a'=b-\Delta$ on $S$. Every point of
$P=\{a\ge b\}\setminus S$ has $a'>b-\Delta$.
Thus, writing $l(S)=\sum_{u\in S}l_u$ and identifying grid sets
with their frequency sets, we have
\[
                l(S)\ge R_v(P\cup S)-R_v(P)\ge l'(S).
\]
Indeed the smallest total increment of $S$ in the first ordering
occurs when it is placed last in its tie. In the second ordering
all of $P$ already precedes $S$. If $b=\Delta$ then $l'(S)=0$.
It follows that
\[
 \Delta\sqrt{c|S|}\le b\sqrt{l(S)}-(b-\Delta)\sqrt{l'(S)}
     =\norm{g}_{\ell^2(S)}-\norm{g'}_{\ell^2(S)}
     \le\sqrt{|S|}\,\norm{g-g'}_\infty .
\]
Interchange the two arrays for the opposite inequality.

For \eqref{eq:diff}, \namedref{Lemma}{lem:greedy} gives
$\sum p^2(a')^2\le R$ and $\sum(p')^2a^2\le R$. The mixed terms
agree on expanding the following two squares, so
\[
             \norm{pa'-p'a}_{\ell^2}^2
                          \le\norm{pa-p'a'}_{\ell^2}^2.
\]
Subtract $pa'-p'a$ from $pa-p'a'=g-g'$ and use the triangle
inequality.
\end{proof}

\subsection{Passing to continuous functions}
By \eqref{eq:lipschitz} the arrays $a$ have a common Lipschitz
constant $C$. Extend each to $\R^n$ by
$\sup_{y\in L/m}(a(y)-C\norm{x-y}_2)_+$.
The extensions are uniformly bounded and supported on a fixed
compact set. Passing to a subsequence, they converge uniformly
to a Lipschitz function $a_\infty$ with
$g\le a_\infty\le c^{-1/2}g$. Put $p_\infty=g/a_\infty$ in $D_i^\circ$ and zero elsewhere.

For a fixed $h\in\R^n$ take grid shifts converging to $h$. Multiplying
\eqref{eq:diff} by $(\det L/m^n)^{1/2}$ gives in the limit
\[
 \norm{(p_\infty+p_\infty') (a_\infty-a_\infty')}_{L^2}
                     \le 2\norm{g-g'}_{L^2}.
\]
Indeed extend grid values constantly on fundamental cells of
diameter $O(1/m)$. These functions converge almost everywhere,
since $p=g/a$ at interior grid points and the boundary has measure
zero. All are bounded on a common compact set. Now take $h=se$,
divide by $2|s|$ and let $s\to0$. Almost everywhere
differentiability and dominated convergence give
\begin{equation}\label{eq:energy}
     \norm{p_\infty\partial_e a_\infty}_{L^2}
                 \le\norm{\partial_e g}_{L^2}
                         \qquad(\norm e_2=1).
\end{equation}

\subsection{The upper bound from the energy}\label{sec:upper}
Let $P$ be any rank-$d$ orthogonal projection and let $\eps>0$.
Write $B_2^n$ for the Euclidean unit ball. Set
\[
              B=\sqrt d\,P B_2^n+\eps B_2^n .
\]
The small thickening ensures that $B$ has interior. Given $t>0$,
lower the weights by taking their local minima,
\[
       w^-_u=\min_{b\in L\cap mtB}w_{u+b},\qquad
       Z=Z_v(w),\quad Z^-=Z_v(w^-).
\]
The useful feature of this operation is the following inclusion
at every positive level,
\begin{equation}\label{eq:inclusion}
                 E_s(w^-)+(L\cap mtB)\subseteq E_s(w).
\end{equation}
A polynomial from the smaller space can therefore be multiplied
by any polynomial supported in $L\cap mtB$ and remain in the
original space.

By the supporting inequality of \namedref{Lemma}{lem:greedy}, with
$a^-=\sqrt{w^-}$, we have
\[
     0\le Z-Z^-\le\sum_u l_u(w_u-w^-_u)
                    \le 2\sum_u g_u p_u(a_u-a^-_u).
\]
For fixed $t$, a minimum over grid shifts is at least the minimum
of the extension over all shifts in $tB$. Taking such a minimum
is $1$-Lipschitz in the uniform norm. Thus uniform convergence of
the extensions, almost everywhere convergence of the cell values
of $p$, and $Z\det L/m^n\to1$ give
\[
  \limsup_{m\to\infty}\frac{Z-Z^-}{Z}
       \le 2\int g(x)p_\infty(x)
         \left(a_\infty(x)-\min_{y\in tB}a_\infty(x+y)\right)\dd x .
\]
After division by $t$ the parenthesis tends almost everywhere to
$\sqrt d\,\norm{P\nabla a_\infty}_2+\eps\norm{\nabla a_\infty}_2$,
the support function of $B$ at $-\nabla a_\infty$.
The Lipschitz bound justifies dominated convergence.

Restore the body index and write $Z_i=Z_v(w_i)$,
$Z_i^-=Z_v(w_i^-)$ and
\[
                    \rho=\av_i\frac{Z_i^-}{Z_i}.
\]
This is the fraction retained, averaged over all bodies. Write
$a_i,p_i$ here for the limiting functions $a_\infty,p_\infty$
of body $i$. By Cauchy--Schwarz in both $i$ and $x$,
\[
 \av_i\int g_i p_i\|P\nabla a_i\|
 \le \left(\av_i\int p_i^2\|P\nabla a_i\|^2\right)^{1/2}
 \le \left(\tr\left(P\,\av_i\energy(g_i)\right)\right)^{1/2}
 \le \sqrt d .
\]
The middle inequality is \eqref{eq:energy} summed over an orthonormal
basis of the range of $P$. For the full gradient we obtain $\sqrt n$.
Consequently
\begin{equation}\label{eq:upper}
  \limsup_{t\downarrow0}\limsup_{m\to\infty}
                   \frac{1-\rho}{t}\le 2d+2\eps\sqrt n .
\end{equation}
This holds for every fixed rank-$d$ projection $P$. We next
choose one using the common minimizing test.

\subsection{The lower bound from Taylor coefficients}\label{sec:lower}
We continue with the sequence of minimizers of dimension $d>0$.
At a fixed scale $m$ we do two things. First we vary the test by
giving a small positive weight to the $d$ directions in which the
image moves. Minimality bounds the average Taylor degree in those
directions. We then use \eqref{eq:inclusion} to show that restoring
the deleted frequencies creates many new Taylor exponents. The
degree bound controls how many old exponents can share the same
transverse coordinates.

\smallskip\noindent\emph{Coordinates along the free face.}
Choose a point of the free face at which the restriction of $\pi$
has rank $d$ and all free coordinates are nonzero. This is possible
on an open dense subset of the face. Moving the origin there
preserves all orders, since a holomorphic coefficient in the free
variables is identically zero exactly when its germ there is zero.

Choose $d$ of the basis characters with independent differentials
on the face. Use their pullbacks minus their values at this point
as the last $d$ coordinates, denoted by $y$. Keep the original
positive-weight variables and complete the coordinate system with
some of the old free variables, recentered. Call the latter the
fiber variables. The inverse function theorem gives local coordinates.
On the free face $\pi$ depends only on $y$ by the constant rank
theorem. This coordinate change preserves orders, since substitution
cannot decrease order in either direction. The new Jacobian is
a unit times the old powers of the positive-weight coordinates.
Here a unit is a holomorphic function that is nowhere zero locally.

Denote a Taylor exponent by $(\alpha,\beta)$, with
$\beta\in\Z_{\ge0}^d$ the powers of $y$ and $\alpha$ the remaining
powers. Let $\ell(\alpha)$ be the old weight of the term.
Order terms by the following four comparisons, in order,
\[
                 \ell(\alpha),\qquad |\beta|_1,\qquad
                |\alpha|_1+|\beta|_1,\qquad (\alpha,\beta)
                          \text{ in lexicographic order}.
\]
The order is additive and every nonempty set has a least element.
Indeed below any fixed weight only finitely many powers of the
positive-weight variables occur. Call the least exponent of a
nonzero Taylor series its \emph{initial exponent}. Initial exponents
add under multiplication.

Let $\mathcal G(E)$ consist of the initial exponents of the nonzero
elements of $V(E)$ pulled back to the chart. We need two facts.
\begin{enumerate}
\item Eliminate the least possible Taylor coefficient, then repeat
in its kernel. This gives a basis with distinct initial exponents,
adapted to the old order. Conversely distinct initials imply linear
independence. Thus
\[
      |\mathcal G(E)|=|E|,\qquad
      R_v(E)=\sum_{(\alpha,\beta)\in\mathcal G(E)} e^{-T\ell(\alpha)/m}.
\]
\item There are at least as many \emph{pure} initials $(0,\beta)$
as the dimension of the space of restrictions of $V(E)$ to the
free face. Indeed eliminate after restriction and lift the chosen
basis elements. All terms of weight zero are independent of the
fiber variables, so their leading exponents are pure.
\end{enumerate}

\smallskip\noindent\emph{Varying the test.}
Give each $y$ coordinate weight $h>0$ and leave all other weights
unchanged. The Jacobian has no $y$ factor, so the cost rises by
exactly $dh$. For each basis element with initial exponent
$(\alpha,\beta)$, the new order is
\[
                       \ell(\alpha)+h|\beta|_1
\]
for all sufficiently small $h$. Indeed, the positive weights give a
gap to the next larger old order, and our ordering chose the least
tangential degree among terms of minimum old order. At fixed $m$
there are only finitely many bases in use. Keeping them gives an
upper bound on the perturbed objective which is exact at $h=0$.
Its right derivative must be nonnegative by minimality.

For each body and level, put
$\mathcal G_{i,s}=\mathcal G(E_s(w_i))$. Differentiating the
logarithms in \eqref{eq:objective} gives
\begin{equation}\label{eq:moment}
  \av_i\frac1{Z_i}\int_0^\infty
       \sum_{(\alpha,\beta)\in\mathcal G_{i,s}}
          |\beta|_1 e^{-T\ell(\alpha)/m}\,\dd s\le\frac{md}{T}.
\end{equation}
In words, the mean tangential degree is at most $md/T$ if we first pick a body uniformly and then sample its weighted initials.

\subsection{Restoring the deleted frequencies}
Put $V_d=\vol_d(\sqrt d\, B_2^d)$. The following is the only step
that uses $\tau(L^*)\ge1$.

\begin{lemma}[Counting independent restrictions]\label{lem:count}
Along a further subsequence there is a fixed rank-$d$ projection
$P$ such that, for every fixed $t,\eps>0$, the restrictions to the
free face of characters from
\[
           L\cap mt\left(\sqrt d\,P B_2^n+\tfrac{\eps}2 B_2^n\right)
\]
span a space of dimension at least $(mt)^d V_d(1-o(1))$ as
$m\to\infty$.
\end{lemma}

\namedref{Appendix}{app:count} proves the lemma. In brief, on each
free face one can distinguish characters by a rank-$d$ quotient
of $L$. The projected lattice has determinant at most one, giving
at least the volume of the projected ball to leading order. The
proof takes care of the fact that the quotient may vary with $m$.

Use this $P$ for every body in \namedref{Section}{sec:upper}.
For fixed $i,s,\alpha$, abbreviate $w_i$ to $w$ and let
\[
 G^-=\{\beta:(\alpha,\beta)\in\mathcal G(E_s(w^-))\},\qquad
 G=\{\beta:(\alpha,\beta)\in\mathcal G(E_s(w))\}.
\]
These are nested sets. Write $k=|G^-|$. We claim that whenever
$k>0$,
\begin{equation}\label{eq:increase}
          |G|^{1/d}\ge k^{1/d}+mt V_d^{1/d}(1-o(1)).
\end{equation}

Indeed let $J$ be the set of pure tangential exponents from the
frequencies of \namedref{Lemma}{lem:count}. The remaining allowance
$mt(\eps/2)B_2^n$ supplies all pure exponents in $\{0,1\}^d$.
For this, take the squarefree products of the $d$ character
differences defining $y$. Their frequencies belong to a fixed
finite set since the characters come from one fixed lattice basis.
Multiplication of the three kinds of polynomials adds their initials,
and \eqref{eq:inclusion} keeps the product in $V(E_s(w))$. Hence
\[
                       G^-+J+\{0,1\}^d\subseteq G .
\]
The purpose of the last summand is to allow unit cubes. Adding
$[0,1]^d$ to each of $G^-$ and $J$ produces two sets of volumes
$k$ and $|J|$, whose sum lies in $G+[0,1]^d$. Brunn--Minkowski
gives $|G|^{1/d}\ge k^{1/d}+|J|^{1/d}$, proving
\eqref{eq:increase} with an error uniform in $s,\alpha$.

\subsection{The lower bound on the loss}
Choose $i$ uniformly. Given $i$, sample a level $s$ and an exponent
$(\alpha,\beta)\in\mathcal G_{i,s}$ with probability density
$e^{-T\ell(\alpha)/m}\,\dd s/Z_i$ per exponent. The rank formula
makes this a probability law. By \eqref{eq:moment},
$\E|\beta|_1\le md/T$. Conditional on $i,s,\alpha$, the exponent
$\beta$ is uniform in $G$, so
\[
                \rho=\E\frac{|G^-|}{|G|}.
\]
Put $\kappa=|G|^{1/d}$. The unit cubes based at $G$ have total volume
$\kappa^d$ and lie in the positive orthant. Among sets of that
volume in the orthant, the integral of $|x|_1$ is smallest on the
simplex $|x|_1\le(d!)^{1/d}\kappa$, which takes the smallest values
of the integrand first. The mean on the cubes is the mean degree
plus $d/2$. Comparing it with the mean on the simplex and averaging gives
\[
   \frac{d}{d+1}(d!)^{1/d}\E\kappa
      \le\E|\beta|_1+\frac d2\le d\left(\frac mT+\frac12\right).
\]
Write $a=mt V_d^{1/d}(1-o(1))$ for the common increment in
\eqref{eq:increase}. Even if $G^-$ is empty,
\[
       \frac{|G^-|}{|G|}\le(1-a/\kappa)_+^d
                     \le\frac{\kappa}{\kappa+da}.
\]
The last inequality follows from $(1-x)^{-d}\ge1+dx$ for $0\le x<1$.
Jensen's inequality now gives
\[
     1-\rho\ge\E\frac{da}{\kappa+da}\ge\frac{da}{\E\kappa+da}.
\]
Divide by $t$, first let $m\to\infty$, then let $t\downarrow0$.
We conclude that
\begin{equation}\label{eq:lower}
   \liminf_{t\downarrow0}\liminf_{m\to\infty}\frac{1-\rho}{t}
         \ge dT\,\frac{(d!V_d)^{1/d}}{d+1}\ge dT .
\end{equation}

The factor $(d!V_d)^{1/d}/(d+1)$ is at least one. For $d=1$ it equals one.
For $d\ge2$, exponentiating the inequality
$-\sqrt d\,\norm{x}_2\ge -(d+\norm{x}_2^2)/2$ and integrating gives
\[
 \frac{d! V_d}{d^d}
     =\int_{\R^d} e^{-\sqrt d\,\norm{x}_2}\,\dd x
     \ge (2\pi/e)^{d/2}\ge (1+1/d)^d .
\]
The equality follows by integrating over concentric balls, and
the last inequality uses $\sqrt{2\pi/e}>3/2$.

Comparing \eqref{eq:upper} and \eqref{eq:lower} gives
$Td\le 2d+2\eps\sqrt n$ for every $\eps>0$. This contradicts
$T>2$ and $d>0$, proving \namedref{Proposition}{prop:point} and hence
\namedref{Theorem}{thm:energy}.

\clearpage
\section{A second algorithm using nested projections}\label{sec:nested}

We prove \namedref{Theorem}{main} again for a convex body given
by a separation oracle, with the same running time and no inner
radius assumption.

In the Gaussian recursion a direction goes from hidden to visible
to fixed. Here it can pass through several projections before we
fix its value. Near the top a large projection costs little because
its volume enters with a small exponent. This exponent increases
as we move directions down. We cut the body into pieces so that
small fibers offset the cost of the larger projections.

We handle thin sets by restricting the whole chain to a single
lattice layer. To decide where to cut, we vary a linear objective
and track how the mean moves. This lets us compare fiber volumes
without testing membership in a projection.

\subsection{The chain and its potential}\label{nest:state}
Use the change of basis, input length $L$ and outer bound $R_0$
of \namedref{Section}{sec:tree}. The lattice is now $\Z^n$.
At a node we work in a rational affine space $A$ of dimension $k$
with direction space $V$ and affine lattice $A\cap\Z^n$. The
current set $K$ is the intersection of the transformed input with
$A$ and the closed rational halfspaces inherited from earlier cuts.
We can separate in $A$ by testing the cuts and restricting the
original oracle as in \namedref{Section}{sec:box}.

For a compact convex set $C$ and a lattice $D$ in the same space write
\[
 V_D(C)=\frac{\vol C}{\det D},\qquad
 \Phi_D(C)=\Phi_D(\mathbf1_C)
    =\sup_{z,J}\frac{\vol_{\dim J}(C\cap(z+J))}{\det(D\cap J)}
\]
as in \eqref{potential}. In particular $\Phi_D(C)\ge1$ for $C\ne\varnothing$.
For a quotient $P$ with rational kernel, writing $C_y$ for a fiber
translated into the kernel, we have
\begin{equation}\label{nest:factor}
  \Phi_D(C)\le\Phi_{PD}(PC)\sup_{y\in PC}\Phi_{D\cap\ker P}(C_y).
\end{equation}
Indeed, on each tested section a lattice basis adapted to the kernel
factors the normalized measure by Fubini. The projected section
lattice can have finite index in the full lattice of the image
section, which only improves the bound.

We will enumerate an entire projection at once. The following
consequence of \namedref{Lemma}{branch} explains the choice of $\Phi$.

\begin{lemma}\label{nest:count}
For compact convex $C$ in dimension $d$ and every shift $b$,
\[
                 |(b+D)\cap C|\le C_b^d\Phi_D(C)
\]
for an absolute $C_b$.
\end{lemma}
\begin{proof}
Induct on $d$, the case $d=0$ being immediate. For a nonempty
count we can restrict to the affine span of the counted points
if it is proper. Its direction is $D$-rational, and restriction
cannot increase $\Phi$. Otherwise put the uniform law on $C$ in
the covariance range of \namedref{Lemma}{branch} and apply it to
$\mathbf1_C$. For a positive rank $u$ the induction hypothesis
on each fiber and \eqref{br} give $C_b^{d-u}C_2^u\Phi_D(C)$, where $C_2$
denotes the constant in \eqref{br}.
For rank zero, $D+C/2$ covers. Choose a measurable fundamental
domain inside $C/2$ by taking the first admissible lattice
translate of each representative in a fixed parallelepiped.
Its translates by the counted points are disjoint and contained
in $3C/2$. This gives the bound with $C_b\ge\max\{C_2,3/2\}$.
\end{proof}

Keep a chain of rational quotient maps on $A$, with composite
maps $\pi_i$ from $A$ to level $i$ and $\pi_h$ the identity.
Write $X_i=\pi_i K$ and $m_i=\dim\pi_i A$, so that
\[
              K=X_h\longrightarrow X_{h-1}\longrightarrow\cdots
                 \longrightarrow X_0 .
\]
The ranks $m_i$ are known even if $K$ has empty interior.
We use the image of the affine lattice at each level. Write
$L_{-1}=V\cap\Z^n$ and $L_i=L_{-1}\cap\ker\pi_i$, using the
linear parts for directions. At the bottom we measure volume
relative to $\pi_0 L_{-1}$, and in each fiber of $X_j\to X_{j-1}$
relative to $\pi_j L_{j-1}$. For a nonempty node put
\begin{equation}\label{nest:potential}
 U_0=\Phi(X_0),\qquad
 U_j=\sup_{x\in X_{j-1}}\Phi((X_j)_x),\qquad
 Q=\prod_{j=0}^h U_j^{a_j},\qquad a_j=32^{-j}.
\end{equation}
The algorithm never computes these suprema. At the root all images
below $X_h$ are points. Choose the least positive $h$ with
$32^h\ge n\lceil\log_2(2R_0)\rceil$.
Every root section has volume at most $(2R_0)^n$ and its integer
lattice has determinant at least one. Thus $Q_{\rm root}\le e$.

\subsection{The recursion}\label{nest:recursion}
Start each call with the following test, including after a cut.
Accept if any child accepts. We analyze the calls on the event
that the randomized estimates succeed.

\smallskip\noindent\emph{Find a ball or restrict to a layer.}
Discard $A$ if it misses the root ball or has no integer point.
In dimension zero test the point directly. Otherwise apply
\namedref{Lemma}{thin} to $K$. Reject on a certificate of emptiness.
If the lemma returns a proper hyperplane containing every integer
point of $K$, intersect $A$ with it, restrict every map to the new
space and recurse once. In the remaining case we have a relative
ball of radius $r_0$ in $K$. Only then do we enumerate or measure
fibers.

A layer restriction cannot increase any $U_i$. Each new fiber is
contained in an old one, and its direction lattice is a subgroup
of the old lattice because we first restrict $L_{-1}$ and then take
images. Every new rational section is therefore an old rational
section with weakly larger covolume. The same argument applies
to $X_0$. Also each gap $k-m_i=\dim\ker\pi_i$ can only decrease.

\smallskip\noindent\emph{Branch when $m_0=d>0$.}
Use \namedref{Section}{sec:enum} to list the projected lattice
points in $X_0$. For each distinct candidate fix its value by
an affine equation and recurse. The list may contain extra
candidates. We need no membership test in $X_0$, since their
preimages in $K$ are empty. In every nonempty child all ranks
$m_i$ drop by $d$, $U'_0=1$, and the other factors can only
decrease by restriction. Thus \namedref{Lemma}{nest:count} gives
\begin{equation}\label{nest:branch}
           \sum_{\text{nonempty children}}Q'
                      \le C_b^d U_0 (Q/U_0)=C_b^d Q .
\end{equation}
This cancellation is why the bottom exponent is one.

\smallskip\noindent\emph{Test the levels when $m_0=0$.}
Starting at $j=1$, try to certify that one fiber of $X_j\to X_{j-1}$
covers its kernel at scale $2^{-j}$ with the kernel lattice.
A zero-dimensional kernel passes automatically. If all tests pass,
accept. Indeed a cover in a quotient at scale $u$ and a cover by
one fiber at scale $v$ give a cover upstairs at scale $u+v$.
As in \namedref{Section}{sec:halves}, first reserve $v$ times
the base point of the fiber in the projected target, lift the
quotient representation, and correct the residual in the kernel.
The two body terms add to a point of $(u+v)X_j$ by convexity.
Starting with the point $X_0$ gives scale $\sum_{j=1}^h2^{-j}<1$
at the top. Hence $K$ meets every lattice shift.

\smallskip\noindent\emph{Transfer at the first level without a certificate.}
The construction in \namedref{Section}{nest:transfer} adds $q>0$
coordinates of $X_j$ to $X_{j-1}$, leaving the other maps unchanged
except for the factorization through the new image. It covers the
parent by convex pieces and recurses on each. No coordinate is fixed.
Put $t_j=T(j+1)32^j$ for a sufficiently large absolute integer $T$.
There is one central piece at $t=t_j$ and at most $F^q$ pieces at
each larger scale $t=2^b t_j$, $b=1,2,\ldots$. With absolute
constants $H,F,c>0$, the estimates are
\begin{equation}\label{nest:transfercost}
 U'_{j-1}\le(H2^j t)^q U_{j-1},\qquad
 U'_j\le U_j
 \begin{cases}
  1 & b=0,\\
  e^{-ctq} & b\ge1 .
 \end{cases}
\end{equation}
All other factors can only decrease. For example, at $j=1$
the transfer creates a nontrivial bottom projection. Each child
that passes the ball test then branches on its lattice values.

\subsection{Why the costs are summable}
At level $j$ the ratio $\sum Q'/Q$ for a transfer is at most
\[
 (H2^jt_j)^{a_{j-1}q}
 \left[1+\sum_{b\ge1}
   \left(F2^{ba_{j-1}}e^{-cT(j+1)2^b}\right)^q\right]
 \le e^{q\eta_j},
\quad
 \eta_j=a_{j-1}\log(H2^jt_j)+Ce^{-cT(j+1)}.
\]
Indeed the sum of the bases of the $q$th powers is at most
$Ce^{-cT(j+1)}$ for large enough $T$, and $1+\sum z_b^q\le
(1+\sum z_b)^q$ for $z_b\ge0$. The central piece contributes
exactly the initial one in this upper bound. A constant multiplicity
there would cost a constant factor at every level.
Since $\log(H2^jt_j)=O(j+1)$, we have $\sum_{j\ge1}\eta_j=O(1)$.

Give each nonempty node weight
\[
          C_b^k Q\exp\left(\sum_{j=1}^h\eta_j(k-m_{j-1})\right).
\]
A branch drops $k$ by $d$ and preserves every gap, paying for
\eqref{nest:branch}. A transfer decreases just the $j$th gap by
$q$, paying for \eqref{nest:transfercost}. A layer restriction
decreases $k$ and increases neither $Q$ nor any gap. Hence the
sum of the weights of the nonempty children is at most the parent
weight. The root weight is $2^{O(n)}$, and each nonempty node
has weight at least $Q\ge1$. Every edge
decreases $k+\sum_{j=1}^h(k-m_{j-1})$ by at least one. Thus the
depth is at most $(h+1)n$, and the sum of $Q$ at each depth is
$2^{O(n)}$. An empty call can only reject or take another layer,
so it costs at most $n+1$ such tests. We charge these to the
attempt that created the empty child, or to the root if it is empty.

\subsection{Constructing a transfer}\label{nest:transfer}
Fix a level $X_j\to X=X_{j-1}$ with nonzero kernel $R$ and kernel
lattice $D$. We must decide which directions to keep in the
kernel. Keeping too many can hide a thin direction. Keeping too
few can make the enlarged projection too expensive. Both corrections
below increase the same quantity.

Start with $W=R$. For a trial $D$-rational subspace $W\subseteq R$ put
$s=\dim W$, $q=\dim R-s$ and $\Delta=P_{W^\perp}D$, taking the
orthogonal complement inside $R$. Let $Y$ be the image of $X_j$
modulo $W$. A point $p=(x,y)\in Y$ specifies $x\in X$ and $q$
additional coordinates $y$. Write $B_p$ for the remaining $W$-fiber.
Set
\[
 g(p)=V_{D\cap W}(B_p),\qquad v=\max_{p\in Y}g(p),\qquad S(W)=A_j^{-s}v .
\]
Here $g=1$ on $Y$ if $s=0$. Take $b_j=B_*2^j$ with $B_*$ an
integer at least $\max\{4C_0,4\sqrt{2P_0},1\}$, and $A_j=C_*'b_j$
for a sufficiently large absolute integer $C_*'$. Choose $p_*$ with
$g_*=g(p_*)\ge0.99v$ as in \namedref{Section}{nest:queries}.

\smallskip\noindent\emph{Removing directions from $W$.}
If $s=0$, skip the dual search below. Otherwise put the covariance
of $B_{p_*}$ between $I/2$ and $2I$, transforming $D\cap W$ as well. In such coordinates the maximum
of any rank-$r$ orthogonal marginal density of the uniform law
lies between $c_0^r$ and $C_0^r$. The upper bound is
\namedref{Lemma}{density-bound}. For the lower bound a ball of
radius $2\sqrt r$ about the mean carries at least half the mass.

Apply \namedref{Proposition}{dsp} to $(D\cap W)^*$. If the
returned block $N$ has $\nd(N)\le A_0 b_j$, replace $W$ by the
annihilator $W'$ of $N$ inside $W$, pulled back to the original
coordinates. Indeed, the projection onto $\spn N$ has lattice
$N^*$. By the marginal lower bound some section of $B_{p_*}$
parallel to $W'$ has normalized volume at least
$g_*c_0^u/\det N$, where $u=\rk N$. Thus
\[
  S(W')/S(W)\ge0.99\bigl(A_j c_0/(A_0 b_j)\bigr)^u\ge2 .
\]
Restart at $W'$. If no block is removed and $s>0$, then
$\tau((D\cap W)^*)>b_j$, so
\namedref{Corollary}{support} gives a cover of $W$ by $B_{p_*}$
at scale $2^{-j}$. For $q=0$ this certifies the level. Henceforth
$q>0$. If $s=0$, \eqref{nest:mid} below is immediate since $g=1$.

\smallskip\noindent\emph{Controlling boundary sections.}
As in the proof of \namedref{Lemma}{branch}, each rational section
of $B_{p_*}$ of codimension $r$ has normalized volume at most
$(C_0/b_j)^r g_*\le4^{-r}g_*$. Consequently
\begin{equation}\label{nest:mid}
 \Phi_{D\cap W}(B_p)\le g\bigl((p+p_*)/2\bigr)^2/g_* .
\end{equation}
Indeed, fix a parallel section of $B_p$ of normalized volume $a$.
Let $f(z)$ be the normalized volumes of the corresponding sections
of $B_{p_*}$, with lattice-normalized transverse measure $\dd\nu$.
Brunn--Minkowski on these sections and the transverse change of
variables give
\[
 g\bigl((p+p_*)/2\bigr)
 \ge 2^{-r}\sqrt a\int\sqrt f\,\dd\nu
 \ge 2^{-r}\sqrt a\,g_*/\sqrt{\sup f}\ge\sqrt{a g_*}.
\]
This works even when $g(p)=0$.

\smallskip\noindent\emph{Putting directions back.}
By log-concavity of $g$ the sets
\[
 S_-=\{p\in Y:g(p)\ge e^{-q}v\},\qquad
 S_+=\{p\in Y:g(p)\ge e^{-2q}v\}
\]
are convex bodies. Use a polyhedron $P$ with at most $F^q$ rows,
each with slack at least one on $S_-$. Write $P^+$ for the result
of increasing each right hand side by one. We require a symmetric
convex body $K_0\subseteq D_0-D_0$ for some $D_0=(S_+)_{x_0}$
such that every nonempty vertical fiber satisfies
\begin{equation}\label{nest:envbound}
 \vol_q(K_0+P_x^+-P_x^+)\le M^q\vol_q K_0 .
\end{equation}
Here $F,M$ are absolute. Sections~\ref{nest:queries}--\ref{nest:envelope}
construct these objects. We first show how to use them. Put $K_0$ in the same covariance range as
above, transforming all vertical coordinates and $\Delta$ together.
The marginal bounds give $c^q\le w=\vol_q K_0\le C^q$.

For any vertical subspace $J$, every $J$-section of every $P_x^+$
has volume at most $C^q$. Indeed, translate the section into
$P_x^+-P_x^+$ and add $K_0$. Each slice over the projection of
$K_0$ onto $J^\perp$ contains a translate of the section.
That projection has volume at least $C_0^{-\dim J^\perp}$ by the
marginal upper bound, so \eqref{nest:envbound} proves the claim.

Conversely, some $J$-section in a vertical fiber of $S_-$ has volume
at least $c^q$. Indeed, $\vol_q D_0\ge 4^{-q} w$ by integrating
$\vol_q(D_0\cap(D_0+z))$ over $(D_0-D_0)/2$, where each intersection
contains a translate of $D_0/2$. Mixing $(x_0,D_0)$ with $p_*$,
with weight $1/3$ on the former, puts a translate $D_1$ of $D_0/3$
inside a fiber of $S_-$ by log-concavity. Some $J$-section of
$K_0$ has volume at least $c^q$ by the marginal lower bound.
Add this section to a translate of $D_1$ in the corresponding
difference fiber of $P^+$. As above, \eqref{nest:envbound} bounds
the volume of the $J^\perp$-projection of $D_1$ by $C^q$.
Fubini now gives the desired section.

Apply \namedref{Lemma}{cut} to $\Delta$ at threshold one,
obtaining $N$. For every sublattice $N'\subseteq\Delta$,
\[
  \det N'\ge\det(N'\cap N)\ge C_1^{-q}\det N .
\]
The first inequality uses the residual bound in \eqref{cutprops}
and the second uses its quotient bound after saturating $N'\cap N$
in $N$. If $\det N<(C_3A_j)^{-q}$, with $C_3$ sufficiently large,
then $N\ne0$. Enlarge $W$ to the inverse image $W'$ of $J=\spn N$
in $R$. Integrating $g\ge e^{-q}v$ over the section of $S_-$ just
found gives
\[
       S(W')/S(W)\ge A_j^{-\dim J}e^{-q}c^q/\det N\ge2 .
\]
Restart at $W'$. Otherwise the upper section bound gives
\begin{equation}\label{nest:vertical}
                  \sup_x\Phi_\Delta(P_x^+)\le(C_4 A_j)^q .
\end{equation}
Every restart doubles $S(W)\le U_j$. The ball test
gives $S(R)\ge(r_0/(A_j\sqrt n))^{\dim R}/\det D$ in
the original orthogonal coordinates. Thus the precision bounds
and the bound on $Q$ up to the current node give polynomially
many restarts, since $\log U_j\le32^j\log Q$ and $32^h$ is polynomial.

\smallskip\noindent\emph{Cutting the body.}
For $t=t_j,2t_j,4t_j,\ldots$ put $P(t)=p_*+2t(P-p_*)$, stopping
at the first $t\ge2(n+1)$. Take $P(t_j)$ as one central piece.
At each later scale intersect $P(t)$ with the closed exterior
halfspace of one row of $P(t/2)$, once per row. Pull these cuts
back to the parent. They cover it, since at the last scale
\[
 g\bigl(p_*+(p-p_*)/(2t)\bigr)\ge (1-1/(2t))^s g_*
                                      \ge e^{-q}v \qquad(p\in Y)
\]
by convexity. Use the first scale containing each point.
We round the pulled-back rows as in \namedref{Section}{nest:precision}.
Each row changes by at most $1/8$ on the root ball. The unit slack
on $S_-$ preserves the last-scale inclusion, and the first-scale
rule still works even if rounding spoils nesting.

On any piece of scale $t$, contraction about $p_*$ by $1/(2t)$
lands in $P^+$, since it divides the row error by $2t$. Thus \eqref{nest:vertical}
bounds each vertical section potential by $(2tC_4 A_j)^q$.
Factoring normalized section volume over $X_{j-1}$ inside each
old fiber over $X_{j-2}$, or over $X_0$ directly for $j=1$,
gives $U'_{j-1}\le(H2^j t)^q U_{j-1}$. On the central piece
$U'_j\le U_j$ by restriction. On an outer piece the exterior
row and its margin ensure $z=p_*+(p-p_*)/t\notin S_-$.
Since $z$ lies on the segment from $p_*$ to $(p+p_*)/2$ with
weight $2/t$ on the latter, log-concavity and \eqref{nest:mid} give
\[
 \Phi_{D\cap W}(B_p)
 \le g_*\bigl(g(z)/g_*\bigr)^t
 \le U_j(e^{-q}/0.99)^t\le U_j e^{-0.98tq}.
\]
All other factors can only decrease, proving \eqref{nest:transfercost}.

\subsection{Finding large fibers with a separation oracle}\label{nest:queries}
We need a point $p_*$ with $g(p_*)\ge0.99v$ and, when $q>0$,
a way to find a point in $S_+$ nearly maximizing a linear form
over $S_-$. A direct search might ask for the volume of a fiber
with empty interior. Instead we bias the distribution of $p$ in
favor of large fibers and estimate its mean. Varying the bias
will also tell us how much volume we lose by moving in a given
direction.

\smallskip\noindent\emph{Coordinates.}
Let $\pi$ be the map from $K$ onto $Y$. We have a ball of radius
$r_0$ in $K$ from \namedref{Lemma}{thin}. Round $K$ by concentric
ellipsoids and project them as in \namedref{Section}{sec:proj}.
Use coordinates on $Y$ in which the inner ellipsoid contains
$B_2$ about its center $c$ and the outer one has polynomial radius.
For $p=(x,y)$ preserve the vertical fibers by a block lower
triangular change of coordinates. This follows by eliminating the
horizontal block first in the $LDL^\top$ factorization of the
shape matrix and using approximate square roots. The center $c$
lifts to the center of the inner ellipsoid in $K$, which contains
a ball of known radius $\rho\ge2^{-\poly(L)}$ there. Indeed, the
outer ellipsoid contains the radius-$r_0$ ball and the ellipsoids
differ by a polynomial factor.

\smallskip\noindent\emph{Trading volume for a linear objective.}
Write $f(p)=\log(v/g(p))$, with value $+\infty$ when $g(p)=0$.
This is convex, with minimum zero. Given a rational linear form
$a$ with $|a|\le H_0$ on $Y$, a parameter $\lambda\ge0$ and
$0<\eps<1$, we find a rational $p_\lambda\in Y$ satisfying
\begin{equation}\label{nest:tilt}
 \lambda a(p_\lambda)-f(p_\lambda)
 \ge\max_{p\in Y}\{\lambda a(p)-f(p)\}-\eps .
\end{equation}
We use polynomially bounded $H_0,\lambda,1/\eps$ with polynomial-bit
rational data. The algorithm does not evaluate $f$.

Take $m=\lceil 2(n+1)/\eps\rceil$ copies of the fiber at the
same point. On the body
\[
 \mathcal B_m=\{(p,z_1,\ldots,z_m):p\in Y,\ z_i\in B_p
                  \text{ for all }i\}
\]
use density proportional to $\exp(m\lambda a(p))$. The exponent
is bounded in absolute value by $m\lambda H_0$. To apply
\namedref{Section}{sec:proj}, take the lift
\[
 \{(w_1,\ldots,w_m)\in K^m:\pi w_1=\cdots=\pi w_m\}.
\]
Separate one copy at a time in the subspace of the displayed
equalities. The diagonal copy of the center of the radius-$r_0$
ball gives a relative ball of radius $r_0$ there, and the outer
radius is at most $\sqrt m R_0$. Project each $w_i$ to its
coordinates $(p,z_i)$ in $X_j$, keeping the common $p$ once.
It is essential to take the tilted law on this \emph{image},
so that the unused coordinates of the lifts contribute no
volume factor.

The marginal of $p$ is proportional to
$g(p)^m e^{m\lambda a(p)}$. Put $F=f-\lambda a-\min_Y(f-\lambda a)$.
For $d=\dim Y$ the function
\[
                t^d\int_Y e^{-tF(p)}\,\dd p
\]
is nondecreasing for $t>0$. Indeed, for $t'>t$ contract $Y$
toward a minimizer by $t/t'$ and use convexity of $F$.
Differentiating at $m$ gives $\E F\le d/m$. By Jensen the mean
$\mu$ satisfies $F(\mu)\le\eps/2$.

To allow for numerical error, put
$\theta=\eps/(8(s+1+\lambda H_0))$. Use the moment estimate to
return a rational $p_\lambda$ within $\theta/2$ of
$(1-\theta)\mu+\theta c$. This takes inverse-polynomial accuracy
since the rounded image has polynomial diameter. Then
$p_\lambda=(1-\theta)\mu+\theta z$ for some $z\in c+B_2/2$.
Its fiber contains a translate of $(1-\theta)B_\mu$. Hence
\[
 F(p_\lambda)-F(\mu)
 \le -s\log(1-\theta)+2\theta\lambda H_0\le\eps/2 ,
\]
proving \eqref{nest:tilt}.

Take $\lambda=0$ and $\eps=1/200$ to obtain $p_*$.
We also need the covariance of $B_{p_*}$ when $s>0$.
Since $z$ is halfway from $c$ to a point of $Y$, $p_*$ is a
mixture of a point of $Y$ and $c$ with weight $\theta/2$ on $c$.
Mix a lift of the former point with the radius-$\rho$ ball over
$c$, using directions parallel to $\ker\pi$. The exact section
$K\cap\{\pi w=p_*\}$ therefore contains a relative ball of radius
$\theta\rho/2$. Its center need not be known. Ellipsoid rounding
with a volume threshold below that of the ball supplies an inner
ellipsoid. Now apply \namedref{Section}{sec:proj} to the image
of this section in $W$. If $Y$ is a point we simply use the
whole lift $K$.

\smallskip\noindent\emph{Support queries.}
Suppose $q>0$. By the same fiber inclusion,
$p_*+(Y-p_*)/(10(n+1))\subseteq S_-$. Translate the center of
the resulting inner ball to zero, so that
\[
      rB_2\subseteq S_-\subseteq S_+\subseteq Y\subseteq RB_2,
      \qquad R,\ 1/r\le\poly(n).
\]
Here $r,R$ denote radii in these coordinates. For
$h_D(u)=\sup_{p\in D}\ip up$ and a rational $u$ of polynomially
bounded norm we will return a point $p\in S_+$ with
\begin{equation}\label{nest:query}
                      \ip up\ge h_{S_-}(u)-1/10 .
\end{equation}
The two sets are the sublevel sets $f\le q$ and $f\le2q$.
We increase the reward for $a(p)=\ip up$ until the loss $f(p)$
is about $3q/2$. The following calculation recovers the loss
from the observed linear objectives alone.

Take $H_0=1+\lceil R\|u\|\rceil$ and set
\[
 \Delta=\frac1{1000H_0},\qquad N=40q/\Delta,\qquad
 \lambda_i=i\Delta,\qquad \eps=\frac1{1000(N+1)} .
\]
For $0\le i\le N$ take $p_i$ from \eqref{nest:tilt} at $\lambda_i$.
Write $a_i=a(p_i)$ and $f_i=f(p_i)$. Testing each of two consecutive
points against the other gives
\[
 \lambda_{i-1}(a_i-a_{i-1})-\eps
 \le f_i-f_{i-1}
 \le\lambda_i(a_i-a_{i-1})+\eps .
\]
Since $0\le f_0\le\eps$, the computable estimates
\[
       \widehat f_i=\sum_{j=1}^i\lambda_{j-1}(a_j-a_{j-1})
       \quad\text{satisfy}\quad
       |f_i-\widehat f_i|\le 2H_0\Delta+(N+1)\eps<1/100 .
\]
Indeed, the difference of the two sums without the errors is
just $\Delta(a_i-a_0)$.

If the estimates never reach $3q/2$, take $p_N$. Then $f_N<2q$,
and comparison with a maximizer on $S_-$ gives
$a_N\ge h_{S_-}(u)-(q+\eps)/(40q)$. Otherwise let $i$ be the
first crossing. Interpolate $p_{i-1}$ and $p_i$ so the same
convex combination of their estimated losses is $3q/2$. Write
$p$ for the result and $\bar f$ for the combination of their
true losses. By convexity $f(p)\le\bar f\le3q/2+1/100<2q$.
Both endpoints are within $\eps+2H_0\Delta$ of optimal at
$\lambda_i$, since the change of parameter alters each objective
by at most $H_0\Delta$. Comparing with $S_-$ gives
\[
 \lambda_i a(p)-\bar f
 \ge\lambda_i h_{S_-}(u)-q-\eps-2H_0\Delta .
\]
As $\bar f\ge3q/2-1/100$, this even gives $a(p)\ge h_{S_-}(u)$.

In either case we can put the answer on a fixed dyadic grid.
Contract toward zero by an inverse-polynomial fraction $\gamma$
and round within $\gamma r/2$. Convexity keeps the result in
$S_+$, and we choose $\gamma$ small enough to lose at most $1/40$
in the objective, leaving room in \eqref{nest:query}.

\subsection{A finite list of directions}\label{nest:directions}
We build a symmetric polytope $K_0$ inside one difference fiber of
$S_+$. Write $C$ for the current polytope in $\R^q$.
For an origin-symmetric convex set $D$ define
\[
 A_C(D)=\frac{1}{q\vol C}
     \left.\frac{d}{dt}\vol(C+tD)\right|_{t=0+}.
\]
Two consequences of the mixed volume formula \cite{Sch} are
\begin{equation}\label{nest:mixed}
 \frac{\vol(C+D)}{\vol C}\le(1+A_C(D))^q,\qquad
 \frac{\vol((1-\lambda)C+\lambda D)}{\vol C}
 \ge q\lambda(1-\lambda)^{q-1}A_C(D)\quad(0<\lambda<1).
\end{equation}
The first follows by concavity of the volume radius and the
second by retaining the first mixed term of the volume polynomial.
Writing $f=\|\cdot\|_C$ for the gauge of $C$, we also have
\[
            A_C(D)=\E h_D(\nabla f(Z)),\qquad Z\text{ uniform on }C .
\]
Indeed, over the cone from zero to a facet of unit outer normal
$u$, the gradient is $u/h_C(u)$. The probability of this cone is
its facet area times $h_C(u)/(q\vol C)$. Summing gives the first
variation formula.

\begin{lemma}\label{nest:list}
Suppose $r'B_2^q\subseteq C\subseteq R'B_2^q$ with $1/r',R'$
polynomial in $n$. With probability at least $1-\eta$, a paired
list $v_1,\ldots,v_N\in C^\circ$ of length
$N\le C_5^q(1+\log(1/\eta))$ satisfies simultaneously for all
origin-symmetric convex bodies $D$
\begin{equation}\label{nest:width}
       \tfrac14 A_C(D)\le \widehat A(D):=
           \frac1N\sum_i h_D(v_i)\le4 A_C(D).
\end{equation}
Here paired means that each direction occurs together with its
negative. The same inequalities hold for lower-dimensional sets.
\end{lemma}

\begin{proof}
Normalize $A_C(D)=1$, ignoring the trivial set $\{0\}$.
Then $D\subseteq qC$. Indeed, if $z\in D$ is nonzero, the
derivative for adding $[-z,z]$ is $2\|z\|$ times the volume of
the projection onto $z^\perp$. The longest chord of the symmetric
body $C$ parallel to $z$ has length $2\|z\|/\|z\|_C$, so
$1\ge A_C([-z,z])\ge\|z\|_C/q$.

A maximal $1/2$-separated set in $D$ in its own norm on its
span has at most $5^q$ points by packing. Its symmetric convex
hull $H$ satisfies $D/2\subseteq H\subseteq D$. Round those points
to a $1/100$-net of $qC$ in the norm of $C$, of size at most
$(1+200q)^q$. Rounding changes each support value on $C^\circ$
by at most $1/100$. There are at most
$(1+200q)^{q5^q}$ rounded hulls, padding shorter lists by
repetitions. Their support values lie in $[0,q]$.
Thus Hoeffding's inequality and a union bound give simultaneous
additive error $1/10$ for their sample averages with the stated
sample size. Undoing the rounding and using
$H\subseteq D\subseteq2H$ gives \eqref{nest:width}, even allowing
another $1/100$ of sampling bias. Append negatives to the list.

\smallskip\noindent\emph{Finite precision.}
For clarity, the net is used only in the proof. To sample, use
the grid walk of \cite[Lemma~B.1]{AC} on $C$ rescaled by $1/r'$,
padding to dimension three by intervals if needed. For any
inverse-polynomial $\xi$ its output $Z'$ can be coupled to $Z$
with $\|Z'-Z\|\le\xi$ except with probability $\xi$. Indeed the
union of accepted cubes contains the body and lies inside a
$(1+\beta)$-dilate with $\beta$ arbitrarily small at polynomial
cost. Take $\beta\le\xi/(10(q+3))$, cube diameter at most $\xi$
in original units and mixing error at most $\xi/2$.
Choose any $v'\in C^\circ$ maximizing $\ip{v'}{Z'}$, so
$v'\in\partial f(Z')$.

The gradient can jump between facets. To bound the resulting bias,
write $L_f=1/r'$ and $D_i f(z)=(f(z+t e_i)-f(z))/t$.
On the good coupling event the subgradient inequalities give
\[
 |v'_i-\partial_i f(Z)|
 \le D_i f(Z)-D_i f(Z-te_i)+2L_f\xi/t .
\]
The expected difference of the two quotients is at most
$2L_f qt/r'$ for $0<t<r'$. Translate one integral by $te_i$
and use $|D_i f|\le L_f$ and the fact that the two translates
overlap in a copy of $(1-t/r')C$. Hence
\[
       \E\|v'-\nabla f(Z)\|\le2qL_f(qt/r'+\xi/t+\xi).
\]
Every rounded support is $qR'$-Lipschitz. Choosing $t$ and then
$\xi$ sufficiently small inverse polynomials gives bias at most
$1/100$. The sampled directions are independent before pairing.
\end{proof}

\subsection{Constructing and checking the common polyhedron}\label{nest:envelope}
For $D_x=(S_+)_x$ maintain $C\subseteq D_x-D_x$ for some $x$.
Start at $x=0$ with the cube $[-r/q,r/q]^q$.
A trial either proposes planes for $P$ with $K_0=C$, or proposes
a new $C$ of more than twice the volume. We check proposals before
using them. Since $C\subseteq 2RB_2^q$, at most
$J_*=\lceil q\log_2(2qR/r)\rceil+1$ doublings are possible.
Each update retains $(1-1/(2q))C$, so throughout the construction
\[
       C\supseteq (1-1/(2q))^{J_*}(r/q)B_2^q .
\]
The radius is inverse polynomial. Both \namedref{Lemma}{nest:list}
and the support queries will therefore have polynomial accuracy
requirements.

\smallskip\noindent\emph{Choosing the slopes.}
Draw a list as in \namedref{Lemma}{nest:list} with failure
probability $1/4$, so $N\le F^q$ for an absolute $F$.
We want one plane per direction $v_i$, with a horizontal component
that allows for movement of the fiber. Bars denote averages over
the list. Let $\ell=\dim X$, choose an integer
$B'\ge 1+R\max_i\|v_i\|$, and set
$\rho_*=1/(10B')$, $L_*\ge 2B'/(\rho_*^2 r)$.
Use polynomially bounded upper estimates for $B',L_*$.
Start with $a_i=0$ in $[-L_*,L_*]^\ell$. Query
$(x_i,y_i)\in S_+$ by \eqref{nest:query} so that
\[
 z_i=\ip{a_i-\bar a}{x_i}+\ip{v_i}{y_i}
          \ge h_{S_-}(a_i-\bar a,v_i)-1/10 .
\]

If $\bar z\le512$, propose the rows
\[
               \ip{a_i-\bar a}{x}+\ip{v_i}{y}\le z_i+2 .
\]
Their slack on $S_-$ is at least one. On averaging over $i$,
the horizontal terms cancel. Pairing opposite normals then gives
$\widehat A(P_x^+-P_x^+)\le 2(\bar z+3)\le1030$
for every nonempty fiber. When \eqref{nest:width} holds, the
directions span the vertical space by testing segments, so all
these fibers are bounded.

Otherwise update each $a_i$ by projecting
$a_i-\lambda(x_i-\bar x)$ onto its box, where
$\lambda=1/(8R^2)$. If every average exceeds $512$ for
$m=\lceil16(1+\ell)L_*^2 R^2\rceil$ rounds, let
$(x'_i,y'_i)$ be the time average for index $i$. Then
\begin{equation}\label{nest:payoff}
         \frac1N\sum_i\left(\ip{v_i}{y'_i}
                    -L_*\|x'_i-\bar x'\|_1\right)\ge511 .
\end{equation}
Indeed, the linear term in the average payoff has gradient
$x_i-\bar x$ in each component when using the averaged inner
product. Expand the squared distance to any fixed tuple in the box
before and after the update. Projection cannot increase this
distance. Summing and dividing by $m$ bounds the excess over
any fixed tuple by
$\ell L_*^2/(2\lambda m)+2\lambda R^2\le1$.
Minimizing over the fixed tuple gives \eqref{nest:payoff}.

\smallskip\noindent\emph{Turning the large payoff into volume.}
By \eqref{nest:payoff} at most a fraction $\rho_*$ of the indices
have $\|x'_i-\bar x'\|>\rho_*r$. For every other index mix
$(x'_i,y'_i)$ with the point
$((1-\rho_*)(\bar x'-x'_i)/\rho_*,0)$ of the inner ball, giving
weight $\rho_*$ to the latter. This puts $(1-\rho_*)y'_i$ into
$D_u$ at the common $u=(1-\rho_*)\bar x'$. For exceptional indices
use $(1-\rho_*)\bar y'$ there. The total loss in average scalar
product is at most $3\rho_* B'$. Thus the convex hull $E$ of
the new vertical points satisfies
\[
          \widehat A(E-E)\ge2(511-3\rho_*B')\ge1020
\]
by the sign pairs. Propose
\[
       C'=(1-\lambda_0)C+\lambda_0(E-E),\qquad
                         \lambda_0=1/(2q).
\]
Convexity puts $C'$ in the difference fiber at
$(1-\lambda_0)x+\lambda_0 u$.

\smallskip\noindent\emph{Why confidence does not increase the number of cuts.}
Draw an independent, more accurate list from \namedref{Lemma}{nest:list}
with failure probability $\eta$ and write $\widetilde A$ for its
average. The extra directions are used only to test a proposal.
\begin{itemize}
\item Accept proposed planes if
$\sup_x\widetilde A(P_x^+-P_x^+)\le20000$, over nonempty fibers.
This is one linear program. For each test direction maximize its
scalar product with $y_i^+-y_i^-$, using a common $x$ and separate
$(x,y_i^\pm)\in P^+$, and average the objectives. Reject an
unbounded program. By \eqref{nest:width} applied to segments,
a correct test list detects every nonzero recession direction.
Thus acceptance implies bounded fibers and
$A_C(P_x^+-P_x^+)\le80000$, so \eqref{nest:mixed} proves
\eqref{nest:envbound} with $M=80001$.
\item Accept the proposed update if $\widetilde A(E-E)\ge40$.
A correct test list gives $A_C(E-E)\ge10$, so \eqref{nest:mixed}
gives $\vol C'/\vol C\ge10/4>2$.
\end{itemize}
When both lists satisfy \eqref{nest:width}, the relevant test
always passes, since $16\cdot1030<20000$ and $1020/16>40$.
A rejected proposal leaves $C$ unchanged. Unless a high-confidence
call errs, exhausting $m$ trials requires all $m$ proposal lists
to fail. With fresh randomness this happens with probability at most
$4^{-m}$. We use $\lceil\log_4(1/\eta)\rceil$ trials per stage.
Only the proposal list contributes rows to a child.

\subsection{Precision and running time}\label{nest:precision}
The algorithm uses exact separation only in the current affine
space and its lifts. A path accumulates at most $2^{O(n)}\poly(L)$
cuts. We show that individual rows, affine spaces and lattice
bases have polynomial bit length. Thus testing every inherited
cut at each oracle query is affordable.

\smallskip\noindent\emph{Local data.}
Use Euclidean coordinates on the original subspaces for the
geometric estimates. In computations, use rational bases and
their Gram matrices as in \namedref{Section}{sec:metric}.
In particular orthogonal quotient maps are rational in these
bases. When Euclidean normalization is needed, rational orthogonal
bases with lengths in $[1,2]$ suffice, with constant slack in
the rounding bounds. To normalize a covariance one can use
rational $LDL^\top$ and approximate square roots as before.

The ball test and the construction in \namedref{Section}{nest:queries}
give inner and outer radii with polynomial logarithms for the
oracle lifts. Their dimensions and the linear tilts are polynomial
in $L$. In particular we can round the tilted means in the
coordinates of $Y$ to the indicated absolute precision. For the
uniform covariances, a body in dimension $d$ of width $w$ in a
given direction has standard deviation at least $c w/(d+1)$ in
that direction. Contract the body by $1-1/(d+1)$ toward the
endpoint farther from its mean and integrate the squared deviation
over this copy. The radius bounds and the rational quotient maps
therefore allow polynomial bit length for the covariance estimates.

In the envelope construction, $C$ is a weighted Minkowski sum of
the initial cube and polynomially many differences of convex hulls
of lists of at most $F^q$ points. This gives a linear lift for the
grid walk, with the explicit radii from \namedref{Section}{nest:envelope}.
Find a gauge subgradient by maximizing $\ip vz$
over $h_C(v)\le1$ at a grid point $z$. For each summand use one
variable bounding the scalar products with all its listed vertices,
and bound the weighted sum of these variables by one. For a
difference use two such bounds, one for each sign, and for the
cube use the $\ell_1$ norm. Choose a basic optimum. The number
of variables is polynomial, so its bit length is polynomial as well.
The support witnesses are on the fixed grid of
\namedref{Section}{nest:queries}. Take integer bounds $R,L_*$ after
rounding up. The increments for the slopes then have a common
denominator, and clipping to the box preserves it. The time averages
and the common-fiber correction use only these grid values, the
list size, the round count and the fixed rational parameters.
Each accepted update adds one such list and multiplies earlier
weights by $1-\lambda_0$. Thus no iterated growth of precision is
needed. The larger validation program passes only its decision
to the next step.

\smallskip\noindent\emph{Inherited cuts.}
In the original orthogonal coordinates $Y$ contains a ball of
radius $r_0$. Its map to the rounded coordinates has linear norm
at most $R/r_0$. Thus the pulled-back normals of the proposed
rows have norm at most $\poly(n)/r_0$. Dilation about $p_*$
changes only the right hand side, whose magnitude is at most
$\poly(L)(1+R_0/r_0)$ since $t\le\max\{t_h,4(n+1)\}$.

Round each dilated inequality in the original variables, including
its constant, on the coarsest dyadic grid of mesh at most $1/(8(1+nR_0))$.
Use the same rounded plane for both closed sides. This bounds the
row error by $1/8$ on the entire root ball as required in
\namedref{Section}{nest:transfer}. The cuts can leave arbitrarily
thin pieces. Each child runs its own ball test, so the row length
bound depends only on the root data.

\smallskip\noindent\emph{Lattice encodings.}
We use the kernels $L_i$ of \namedref{Section}{nest:state} to
reconstruct the quotient maps in orthogonal coordinates at each
call. Initially all nonzero kernels are $\Z^n$. On a layer with
integer normal $a$, every $L_i$, including $L_{-1}$, becomes
$L_i\cap a^\perp$. Its determinant grows by a factor at most
$\max\{1,\|a\|\}$ by \namedref{Section}{sec:affine}. The bound
in \namedref{Lemma}{thin} depends only on the root data. A branch
sets $L_{-1}$ equal to the previous $L_0$ and preserves all $L_i$
for $i\ge0$.

At a node with a ball, put $m_{-1}=0$. Project the ball and take
the fiber through its center. The lattice at this level has
determinant $\det L_{i-1}/\det L_i$, so
\[
     U_i\ge(r_0/(2\sqrt n))^{m_i-m_{i-1}}
                      \frac{\det L_i}{\det L_{i-1}}
                      \qquad(0\le i\le h).
\]
Since $\log U_i\le32^h\log Q=\poly(L)$, this bounds
$\log\det L_i$ by $\log\det L_{-1}+\poly(L)$. There are at most
$n$ decreases in dimension, and transfers leave $L_{-1}$ unchanged.
Hence all these logarithms are polynomial in $L$.

For a trial $W$ at level $j$, the lower bound on $S(R)$ in
\namedref{Section}{nest:transfer} and
\[
          S(R)\le S(W)\le (2R_0)^s/\det(D\cap W)
\]
give the same bound for its lifted kernel, whose determinant is
$\det L_j\det(D\cap W)$. At a transfer this becomes the new
$L_{j-1}$, the only changed kernel. Thus every child has bounded
kernel encodings even before the next ball test. This induction
uses the tree bound only up to the current node. All kernels are
primitive in $\Z^n$. Use the normal forms and affine representatives
of \namedref{Section}{sec:affine}, also for extra candidates in an
enumeration. A layer $\ip ax=k'$ with $|k'|>R_0\|a\|$ can be
discarded immediately.

\smallskip\noindent\emph{Completion of the second proof.}
Each layer retains all lattice points, each branch tries every
projected value, and the pieces of a transfer cover the parent.
Every child is a subset of the parent. Thus a solution survives
until acceptance, and a direct test or covering certificate can
only accept a feasible input.

A transfer tries at most $1+O(\log(2n))F^q$ pieces.
\namedref{Section}{sec:enum} lists at most $2^{O(d)} C_b^d U_0$
candidates, including extras, since \namedref{Lemma}{nest:count}
bounds the maximum translated occupancy by $C_b^d U_0$.
Including the scans of inherited cuts and the tests on empty
children, the cost per nonempty node is at most
$2^{O(n)}Q\poly(L,\log(1/\eta))$ since $U_0\le Q$.
The sum of $Q$ at each depth is $2^{O(n)}$ and the depth
is polynomial.

Use the coordinate searches of \namedref{Section}{sec:findpoint}.
For a sufficiently large polynomial $p$, set $\eta=2^{-p(L)}$
in the high-confidence calls and cap the work at the successful-run
bounds. A union bound over $2^{O(n)}\poly(L,p(L))$ calls, including
the searches and retries, gives probability at most $1/4$ of
an error or exhausted retries. Independent repetition and verification
with the original oracle give the time and success probability of
\namedref{Theorem}{main}. The same reduction gives
\namedref{Corollary}{cor:ilp}.

\appendix

\section{Finding a dense sublattice}\label{sec:dsp}

To prove \namedref{Proposition}{dsp}, we first estimate a scalar
quantity using Euclidean closest vector. We then extract a sublattice
of unspecified rank using index-two kernels.

\subsection{Measuring density by a torus integral}
For a rank-$m$ lattice $D$, put $M=D^*$ and $E=\spn D$. Using Haar probability on $E/M$, set
\begin{equation}\label{functional}
 f_M(Q)=\int_{E/M}\inf_{v\in M}(x-v)^TQ(x-v)\,dx,\qquad
 F(D)=\max_{Q\succeq0,\ \tr Q=1} f_M(Q).
\end{equation}
The maximum exists by upper semicontinuity, using bounded representatives
and the infimum of linear forms. The value is positive for every nonzero lattice.
If $D'\subseteq D$
is a nonzero sublattice then $F(D')\le F(D)$. For equal ranks this follows
by enlarging the dual and integrating on a common torus. In lower rank
first saturate $D'$ in its span, then extend a test form by zero on the
orthogonal complement.

\begin{lemma}[The range of an optimal form]\label{range}
Every optimizer has range $U$ spanned by vectors of $D$, and
\[
 F(D\cap U)=F(D),\qquad
 \nd(D\cap U)\le C/\sqrt{F(D)},\qquad
 F(D)\ge c/\tau(D)^2.
\]
\end{lemma}
\begin{proof}
Let $Q$ be an optimizer and put $T=Q^{1/2}$, $U=\operatorname{ran} T$. The closure of $TM$ in $U$ is the orthogonal sum
of a vector space $H$ and a discrete group. Projecting away $H$ leaves
the distance to this closure unchanged. If $H\ne0$, replacing $Q$ by
$TP_{H^\perp}T$ preserves the integral and decreases the trace strictly,
contradicting optimality after rescaling. Thus $P_U M$ is discrete,
as $T$ is invertible on $U$. Its dual in $U$ consists exactly of
the $x\in U$ satisfying $\ip xz\in\Z$ for every $z\in M$, hence is
$D\cap U$. In particular $U=\spn(D\cap U)$.
Projecting Haar measure proves the first equality.

On $U$ the optimal form is positive definite. The Voronoi cell $V$ of
$P_U M$ in this metric, expressed in the original Euclidean coordinates,
is a centrally symmetric convex fundamental domain. Almost every coset
has a unique closest representative, uniformly distributed on $V$.
The derivative of the integral in a direction $B$ supported on $U$ is
$\tr(B\Cov(V))$. Indeed only finitely many lattice translates can minimize
on a bounded fundamental domain for forms in a sufficiently small
neighborhood, and ties occur on a null set. Varying in all traceless
directions yields $\Cov(V)=c I_U$. Evaluating the integral at
the trace-one optimizer gives $c=F(D)$. Applying \namedref{Lemma}{density-bound} to
$V/\sqrt{F(D)}$ gives
\[
 \sqrt{F(D)}\le C\vol_{\dim U}(V)^{1/\dim U}=C/\nd(D\cap U).
\]
Finally, if $S$ spans a minimizing sublattice of rank $s$, test $P_S/s$
in \eqref{functional}. For fixed volume the Euclidean ball minimizes
the second moment about zero. The projected lattice $P_S M$ has determinant $\tau(D)^{-s}$,
so the ball of this volume has radius
$\vol_s(B_2^s)^{-1/s}/\tau(D)\ge c\sqrt s/\tau(D)$.
Its moment per coordinate is the squared radius divided by $s+2$,
proving the lower bound.
\end{proof}

\subsection{Estimating the value}
We give the details since a relative error inverse polynomial in the
input length is important in the search. Write $d_Q$ for the distance
to $M$ and $\mu_Q$ for its supremum. Averaging the triangle inequality
over a uniform point on the torus gives $\mu_Q\le2\sqrt{f_M(Q)}$.
For desired relative error $\varepsilon\in(0,1/2)$ take $b=c_0\varepsilon$
with a sufficiently small absolute $c_0$. Restrict to $Q\succeq bI/m$.
Mixing an optimizer with $I/m$ shows that this loses a factor at most
$1/(1-b)$.

Take independent uniform samples from $(M/p)/M$ for $p$ a power of two
between $20/b$ and $40/b$. For any fixed regularized $Q$, rounding a
Haar point to the nearest grid point in that metric gives a uniform grid
point at distance at most $\mu_Q/p$. Hence the root mean square changes
by at most $2\sqrt{f_M(Q)}/p$. Also $d_Q^2\le4 f_M(Q)$ everywhere.
By Hoeffding's inequality the empirical average estimates $f_M(Q)$ to
relative error $O(b)$ simultaneously for all regularized forms with
failure probability $\eta$ using
\[
 O\bigl(b^{-2}(m^2\log(m/b)+\log(1/\eta))\bigr)
\]
samples. For the simultaneous statement take an operator-norm net of
mesh $b^2/(4m)$ in the feasible set. It has size at most
$(Cm/b^2)^{O(m^2)}$, and nearby forms compare within $1\pm b$ in
Loewner order. The net is used only for analysis.

Maximize the sampled concave function $\widehat f$ by the ellipsoid
method \cite{GLS}. At a rational query $Q$, exact Euclidean closest
vector \cite{MV} gives minimizing residuals $z_i$ for the samples.
The average of $z_i z_i^\top$ is a supergradient even at ties,
since evaluating the same residuals at a new form can only
overestimate the minimum. This gives a separating hyperplane for
the hypograph.

For completeness, in a rational basis with Gram matrix $G$ the
constraints are $\tr(G^{-1}Q)=1$ and $Q\succeq bG/m$. Symmetric
elimination separates a failed semidefinite constraint. In the trace
hyperplane the domain contains the ball about $G/m$ of Frobenius radius
$(1-b)\lambda_{\min}(G)/(2m)$ and lies in the ball about zero of
radius $\tr G$. The residuals have length at most $\sqrt{m/b}$ times
the diameter of a fundamental parallelepiped, so their coefficients
and the cuts have polynomial bit length. Rational inner products
can be realized in Euclidean space using $LDL^\top$ and binary
expansion into sums of rational squares.

Let $v=\widehat f(I/m)$. The sampled optimum lies between $v$ and
$mv$ by comparison of forms. A zero $v$ signals failure. Otherwise
$v$ has polynomial bit length, and additive error $bv$ suffices.
Scaling the domain about an optimizer by $b/(2m)$ gives a set within
$bv/2$ of optimal by concavity. It still contains a relative ball
whose inverse radius has polynomial bit length. This gives the
required accuracy in time $2^{O(m)}\poly(L,1/\eps,\log(1/\eta))$
for sufficiently small $c_0$. In rank one there is only one form.

\subsection{Recovering a sublattice}
\begin{proof}[Proof of \namedref{Proposition}{dsp}]
Here $m$ denotes the starting rank. Scale the input
lattice $D_0$ by a common denominator of its Gram matrix, so that all squared determinants are integral. Hence all nonzero lengths and
all positive-rank determinants are at least one. Let $F_0=F(D_0)$. Call
a lattice good if its normalized determinant is at most
$\sqrt{2}C/\sqrt{F_0}$ with $C$ from \namedref{Lemma}{range}. Choose an integer
$H$ above this threshold. A sufficiently large absolute multiple of one
plus the largest input basis length suffices by the lemma. By Minkowski's
second theorem a good rank-$k$ lattice in $D_0$ is spanned over $\R$ by
vectors of length at most
\[
 T=\lceil(C_4\sqrt m H)^m\rceil.
\]
Indeed the product of its successive minima is at most
$2^kH^k/\vol_k(B_2^k)$, and each minimum is at least one.

Set $D_{\max}=(2^{m+2}T)^m$, $J=m(2+\lceil\log_2D_{\max}\rceil)$
and $\varepsilon=1/(10(J+1))$. Start with $S=\spn D_0$.
While $S\ne0$ perform the following operations.
\begin{enumerate}
\item Record $D_0\cap S$ and initialize $D=D_0\cap S$.
\item While $\det D\le D_{\max}$, estimate $F$ on every index-two
sublattice of $D$ and replace $D$ by one attaining the largest estimate.
The candidates are the kernels of the nonzero linear functionals on
$D/2D$.
\item In a size-reduced LLL basis \cite{LLL} of $D$ with parameter $3/4$, take
the prefix ending at the
last Gram--Schmidt length at most $T$. Replace $S$ by its real span,
using the zero space if the prefix is empty.
\end{enumerate}
Return the recorded lattice of least normalized determinant.

Every lattice visited has positive integral squared determinant
after clearing the initial denominators. Each Gram--Schmidt length is at least $1/\sqrt2$ times the
previous one by the LLL inequalities. The last is therefore at least
$2^{-(m-1)/2}(\det D)^{1/\rk D}>T$ at the rank reduction. Every vector
of length at most $T$ lies in the retained prefix by considering its
last nonzero basis coefficient. Thus the rank drops, and there are at
most $J$ index-two steps, as each doubles the determinant.

Suppose all estimates are accurate. Until a good lattice is recorded,
if $F(D)\ge F_0/2$ then every maximizing range $U$ is proper by
\namedref{Lemma}{range}. Otherwise $D$ and hence its recorded saturation would
be good. Some index-two kernel contains $D\cap U$, by extending a
primitive basis. It preserves the value exactly by monotonicity.
The selected kernel therefore retains a fraction
$(1-\varepsilon)/(1+\varepsilon)$ or more. At a rank drop the maximizing
range is spanned by vectors of length at most $T$, so the recorded
saturation of the retained prefix preserves at least the old value.
In particular
\[
      \left(\frac{1-\varepsilon}{1+\varepsilon}\right)^J>1/2,
\]
so the hypothesis $F(D)\ge F_0/2$ persists by induction until
a good lattice is recorded. In the absence of a
good recorded lattice even the last rank drop would retain a nonzero
space, a contradiction.

Use error probability $\delta/(2^m(J+1))$ per estimate.
The retained prefix has lengths at most $2^{O(m)}T$ by size reduction
and the LLL inequalities. Recompute each saturation in $D_0$ by integer
normal forms. During a phase Hermite bases relative to its starting
basis have entries bounded by the subgroup index. All these bounds have
polynomial bit length. \namedref{Lemma}{range} now proves the approximation
guarantee after undoing the scaling, since
$\sqrt2 C/\sqrt{F_0}\le A_0\tau(D_0)$ for an absolute $A_0$.
There are at most $2^m-1$ kernels per step and $J$ is polynomial
in the input length. Multiplying this cost by the single-exponential
cost of estimating $F$ still gives $2^{O(m)}\poly(L,\log(1/\delta))$.
\end{proof}

\section{Counting independent characters}\label{app:count}

\begin{proof}[Proof of \namedref{Lemma}{lem:count}]
We first fix one free face. The idea is to realize its polynomial
identities at points where the absolute values of many characters
grow at different rates. Characters with distinct growth rates
cannot be linearly dependent.

\smallskip\noindent
\emph{Finding a quotient.}
Regard the restrictions of the basis characters to the face as
holomorphic germs. The $d$ characters used as coordinates in
\namedref{Section}{sec:lower} are algebraically independent, since their
joint image contains an open set. Extend them to a maximal
algebraically independent subcollection $t_1,\ldots,t_h$ of the
basis characters. In the field of meromorphic germs all the basis
characters generate a finite extension of $\C(t_1,\ldots,t_h)$.

To separate their growth rates, specialize $t_i=\exp(j^i)$ for
integers $j\to\infty$. We claim there are points $z(j)\in\T$
with these values satisfying every Laurent identity on the face.
Represent multiplication by each basis character and its inverse by
a matrix over $\C(t_1,\ldots,t_h)$ in one basis of the extension.
These matrices commute and those for $t_i$ are scalar. Their finitely
many denominators are eventually nonzero under specialization
because one monomial in each dominates. Evaluation in the ring
obtained by inverting those denominators preserves all identities
simultaneously. The specialized matrices have a common eigenvector
by successive restriction to eigenspaces. The corresponding
eigenvalues give the desired point, with nonzero coordinates
because we included the inverses.

Pass to a subsequence on which $\log|z(j)^u|$ converges in the
extended real line for every $u\in L$. The vectors with finite
limit form a subgroup $H$ of $L$ with torsion-free quotient.
The quotient has rank at least $h$, since no nonzero integer
combination of $j,j^2,\ldots,j^h$ remains bounded. As a finitely generated torsion-free abelian group, $L/H$
is free. Thus we may compose the quotient map with a surjection onto $\Z^d$, obtaining
\[
                              Q:L\longrightarrow\Z^d .
\]
On any finite set of characters with distinct $Q$-images, each
ratio of two distinct absolute values tends to zero or infinity.
A nontrivial linear relation among their restrictions would hold
at $z(j)$, contradicting dominance of the largest term.
Consequently the restriction dimension on $V(E)$ is at least
$|Q(E)|$.

\smallskip\noindent
\emph{Counting in the quotient.}
Return to the sequence of tests and write $Q_m$ for these maps.
Let $P_m$ project orthogonally onto the complement of the kernel
of the real extension of $Q_m$. Two lattice vectors have the same
$Q_m$-image exactly when they have the same $P_m$-projection.
Pass to a subsequence with $P_m\to P$. For fixed $t,\eps>0$ the
set in \namedref{Lemma}{lem:count} contains, for all sufficiently large $m$,
\[
        E_m=L\cap mt\left(\sqrt d\,P_mB_2^n+
                                  \tfrac{\eps}4 B_2^n\right).
\]
We show that $|P_m E_m|\ge (mt)^d V_d(1-o(1))$.

Write $\Gamma=L\cap\ker P_m$ and $r=n-d$. Since the dual of
$P_mL$ in its span is a rank-$d$ sublattice of $L^*$, the
hypothesis $\tau(L^*)\ge1$ gives $\det(P_mL)\le1$.
The Euclidean covering radius of
$P_m L$ is at most the covering radius $R_L$ of $L$, by projection.

If $\Gamma$ contains $r$ independent vectors of length at most
$\sqrt m$, every projected point lifts with kernel component of
norm at most $r\sqrt m$, by rounding the coefficients in these
vectors. For large $m$ this fits in the thickness $mt\eps/4$.
Thus $P_m E_m$ contains all projected lattice points in the ball
of radius $mt\sqrt d$. Their Voronoi cells cover the ball of
radius $mt\sqrt d-R_L$ and each has volume at most one. This
proves the desired lower bound, including the case $r=0$.

Otherwise $r>0$. Each fiber inside $E_m$ has diameter $O(m)$ and
can be partitioned into $O(m^{r/2})$ cells of diameter less than
$\sqrt m$. In each cell the points have affine dimension at most
$r-1$, since their differences belong to $\Gamma$. The minimum
separation of $L$ bounds their number by $O(m^{(r-1)/2})$ by
packing balls in that affine span. There are therefore at most
$O(m^{r-1/2})$ points per fiber. Since $E_m$ contains the lattice
points in a ball of radius $mt\eps/4$, it has $\Omega(m^n)$ points.
Thus there are $\Omega(m^{d+1/2})$ images, more than required.
\end{proof}

\section{Vanishing orders and lattice points}\label{app:charts}
We prove the two facts about tests used in \namedref{Section}{sec:proof}.
Local integrability reduces to linear inequalities in suitable
coordinates. We then use an isolated failure of integrability to
obtain a nonzero Laurent coefficient.

\subsection{Local coordinates}
\begin{lemma}[Monomial charts]\label{lem:charts}
Given finitely many nonzero Laurent polynomials $F_i$ and a compact
subset of $\T$, one can cover the subset by the images of finitely
many closed polydisks under maps as in \namedref{Section}{sec:tests}.
On an open neighborhood of each closed polydisk one has
\[
            F_i\circ\pi=x^{\nu_i}U_i,\qquad J_\pi=x^\alpha U ,
\]
where $U_i,U$ are nowhere zero. The integer exponents are bounded
in terms of dimension, list length and the degrees after clearing
Laurent powers, independently of the coefficients and the compact set.
\end{lemma}

\begin{proof}
We use embedded resolution of singularities in characteristic zero
\cite{Hir}. After clearing Laurent powers, which are units on $\T$,
resolve the zero set of the product of the polynomials. The resulting
proper map is an isomorphism away from that zero set. In local
coordinates its inverse image is a union of coordinate hyperplanes.
Each pullback and the Jacobian therefore have the stated form.
Properness gives a finite cover over a compact set. The number of
regular preimages is at most one, since two local inverse branches
would persist off the zero set.

We explain why one can bound the exponents uniformly while the
coefficients vary. Parametrize the nonzero polynomials of the given
degree bounds by their coefficients. On a smooth dense open subset
of each irreducible component of the parameter space, resolve the
universal product on the product of this subset with $\T$.
By generic smoothness, after shrinking the open subset, the resolved
space and all intersections of components of the divisor are smooth
over the parameter space. In local coordinates we can thus use the
parameters as additional coordinates transverse to the coordinate
hyperplanes. Restricting to a fiber preserves the monomial powers,
including those of the Jacobian, since the parameter block of the
map is the identity. There are only finitely many components and
multiplicities in this resolution. Repeating on the closed complement
terminates by induction on dimension. This proves the uniform bound.
\end{proof}

\subsection{The local integral}
For any finite nonnegative array $(c_{ji})$, consider
\[
               H(z)=\sum_j\prod_i |F_i(z)|^{2c_{ji}} ,
\]
omitting factors with exponent zero. We call $z$ a point of
divergence if $1/H$ has infinite integral in every neighborhood of $z$.

\begin{lemma}\label{lem:radial}
If a test of positive cost satisfies
\begin{equation}\label{eq:radial}
                 \sum_i c_{ji}v(F_i)\ge A(v)
                             \qquad\text{for every }j ,
\end{equation}
then $\pi(0)$ is a point of divergence. Conversely, cover a compact
neighborhood of a point of divergence by \namedref{Lemma}{lem:charts}.
Some chart contains a lift $y$ of that point and admits a test
of cost one satisfying \eqref{eq:radial} whose weights are supported
on the coordinates vanishing at $y$.
\end{lemma}
\begin{proof}
For the first assertion take disjoint products of annuli
$|x_i|\asymp e^{-t\gamma_i}$ for a sufficiently spaced sequence
of $t$ tending to infinity. Keep the free coordinates in fixed
small annuli. These sets can all be taken in the inverse image of
any prescribed neighborhood of $\pi(0)$ by choosing the annular
constants small. Absolute convergence of the Taylor series gives
$|F_i\circ\pi|\le C_i e^{-tv(F_i)}$. Thus $H\circ\pi$ is at most
a constant times $e^{-2tA(v)}$, while the volume including
$|J_\pi|^2$ is comparable to $e^{-2tA(v)}$. Each product contributes
at least a fixed positive amount. Bounded regular multiplicity
transfers divergence to the target.

Conversely, if the pulled-back integrals including $|J_\pi|^2$
were finite near every lift, a finite subcover of the compact set
of lifts would give integrability in a target neighborhood.
Indeed its complement in the closed polydisks has compact image
missing the point, and critical images have measure zero since the maps
are Lipschitz on the closed polydisks and the critical sets lie on
coordinate hyperplanes. Thus some lift $y$ has a divergent local integral.

Some coordinate of $y$ must vanish, since otherwise every factor
is locally a unit. Near $y$ the nonzero coordinates stay bounded
away from zero.
In the others use logarithmic radii $|x_k|=r_k e^{-s_k}$ with
fixed $r_k>0$ and $s_k\ge0$, and put $s_k=0$ for the nonzero
coordinates. Up to bounded positive factors the radial integrand
is
\[
       \exp\left(2\min_j\sum_i c_{ji}\ip{s}{\nu_i}
                             -2\ip{s}{\alpha+\mathbf1}\right).
\]
If the exponent were negative throughout the compact simplex
$\ip{s}{\alpha+\mathbf1}=1$ of these allowed weights, homogeneity
would give exponential decay. Thus some point on the simplex has
nonnegative exponent. The corresponding test on the chart has
$v(F_i)=\ip{s}{\nu_i}$, as required.
\end{proof}

\begin{proof}[Proof of \namedref{Lemma}{lem:compact}]
Fix a list and a cost-one test, and put $b_i=v(F_i)$. If some
$b_i>0$, apply \namedref{Lemma}{lem:radial} to
\[
                          H=\sum_{i:b_i>0}|F_i|^{2/b_i}.
\]
The first assertion gives divergence and the second gives a
monomial chart with a cost-one test of orders at least $b_i$ for
all $i$. If all $b_i$ vanish, any chart works. On a given chart
the possible normalized order vectors are the linear image of
the compact simplex $\ip{s}{\alpha+\mathbf1}=1$, $s\ge0$.
By \namedref{Lemma}{lem:charts} only finitely many integer arrays
$(\alpha,(\nu_i)_i)$ can occur across the family. Take the union
of the images corresponding to the arrays that actually occur.
\end{proof}

\subsection{Isolating a point of divergence}
\begin{proof}[Proof of \namedref{Lemma}{lem:pairs}]
Fix a minimizer $v_*$ and write $a_i=h_i(v_*)$. The zero test
has dimension $n$, so the minimum is strictly less than $\sum_i c_i$.
In particular some $a_i$ is positive. Also
$\min_i h_i(v)=-A(v)$ for every test, since a linear combination
of the $F_i$ is a character.

Let $\mathcal Q$ be the vertices of the polytope of probability
vectors $\omega$ with $\omega\cdot a\ge0$. Consider the inequalities
\begin{equation}\label{eq:bad}
                 \omega\cdot h(v)\ge0\qquad(\omega\in\mathcal Q).
\end{equation}
The minimizer $v_*$ satisfies them and has positive cost.
For any positive-cost test $v$ satisfying them we claim
$h(v)\ge\lambda a$ for some $\lambda>0$. Indeed the inequalities
hold throughout the polytope by linearity. Take
$\lambda=\min_{a_i>0} h_i(v)/a_i$. Testing the unit vectors with
$a_i\ge0$ proves the claim on those indices. For $a_j<0$, pair
$j$ with an index $i$ attaining the minimum and use the probability
vector proportional to $(-a_j)e_i+a_i e_j$. This yields
$h_j(v)\ge\lambda a_j$. Since $\min_i h_i(v)<0$, we have
$\lambda>0$. Now $v/\lambda$ has objective at most that of $v_*$.
It is a minimizer, so it has dimension zero, as does $v$.

Set
\[
                 \psi=\log\sum_{\omega\in\mathcal Q}
                           \prod_i |F_i|^{2T\omega_i/m}.
\]
\namedref{Lemma}{lem:radial} applies with $c_{\omega i}=T\omega_i/m$.
Its inequalities are exactly \eqref{eq:bad}, so $e^{-\psi}$
has a point of divergence $x_*$. Cover a compact neighborhood
of $x_*$ by finitely many monomial charts. Each point of divergence
in its interior lifts to the free face of a test satisfying
\eqref{eq:bad}. Since every such cost-one test has dimension zero,
the chart is constant on that face. There are only finitely many
coordinate faces in the cover, hence only finitely many possible
images. Shrink the neighborhood to isolate $x_*$.

\smallskip\noindent
\emph{The growth bound.}
Write $z_i=e^{\zeta_i}$ with $\zeta_i$ taken modulo $2\pi i\Z$,
and define $y\in\R^n$ by $\ip{b_i}{y}=\Re\zeta_i$ for the lattice
basis from \namedref{Section}{sec:tests}. Thus $\log|z^u|=\ip uy$.
Use flat volume $\dd V$ in the $\zeta$ coordinates, which locally
differs from ordinary complex volume by a smooth positive factor.
Let $h_D(y)=\max_{x\in D}\ip xy$. Since the supports of the $F_i$
lie in $mD$, we have $|F_i(z)|\le C_i e^{m h_D(y)}$ and therefore
\begin{equation}\label{eq:growth}
                         \psi\le C+2T h_D(y).
\end{equation}

\smallskip\noindent
\emph{Making a holomorphic function.}
Fix a target $b\in\R^n$ and $\eps>0$. Set
\[
            \Psi=\psi+2\ip by+\eps\sqrt{1+\norm y_2^2}.
\]
Choose a smooth cutoff $\chi$ equal to one near $x_*$ and compactly
supported in the neighborhood just constructed. We will correct
$\chi$ to a holomorphic function by finding $u$ such that
\begin{equation}\label{eq:solve}
             \dbar u=\dbar\chi,\qquad
             \int_\T |u|^2 e^{-\Psi}\,\dd V<\infty .
\end{equation}
Here $\dbar$ is the vector of derivatives in the conjugate complex
coordinates.

We use the classical H\"ormander $L^2$ estimate \cite{Hor}. On a
pseudoconvex domain with smooth strictly plurisubharmonic weight
$\phi$, a smooth compactly supported $\dbar$-closed $(0,1)$-form
$f$ admits a solution $\dbar u=f$ satisfying
\[
          \int |u|^2e^{-\phi}\,\dd V_z
          \le\int \frac{|f|^2}{\lambda_{\min}(H_\phi)}
                               e^{-\phi}\,\dd V_z .
\]
Here $H_\phi=(\partial^2\phi/\partial z_i\partial\bar z_j)_{ij}$
and $V_z$ is Euclidean volume. The domain $\T$ is pseudoconvex, as
$\sum_i(|z_i|^2+|z_i|^{-2})$ is a strictly plurisubharmonic exhaustion.
Adding $\sum_i\log |z_i|^2$ to the weight converts the volume to
$\dd V$ without changing the complex Hessian.

For a smooth weight replace every $|F_i|^2$ in $\psi$ by
$|F_i|^2+\delta$, $\delta>0$, and call the modified $\Psi$ in
\eqref{eq:solve} $\Psi_\delta$. Its complex Hessian is positive
definite. Each $\log(|F_i|^2+\delta)$ is plurisubharmonic, and the
convex increasing map $(s_j)\mapsto\log\sum_j e^{s_j}$ preserves
this property by the chain rule. The linear term in $y$ has zero
complex Hessian. The last term in $\Psi$ supplies a uniform positive
lower bound on the compact support of $\dbar\chi$.

Thus the solutions for $f=\dbar\chi$ have uniformly bounded weighted
norms, since $e^{-\Psi}$ is integrable on this support.

As $\delta\downarrow0$,
take a subsequence converging weakly in $L^2$ on compact sets.
The equation passes to the limit in distributions. For any fixed
$\delta_0>0$ the norm bound passes to the limit on each compact
set with weight $e^{-\Psi_{\delta_0}}$ by weak lower semicontinuity
and monotonicity. Exhaustion and monotone convergence give
\eqref{eq:solve}.

The function $F=\chi-u$ is holomorphic, as is $u$ near $x_*$.
Indeed solutions of the homogeneous equations can be mollified
locally, and the holomorphic mollifications converge locally
uniformly by the mean value bound. Nonintegrability at $x_*$
forces $u(x_*)=0$. This is the reason for constructing the
singularity. It guarantees $F(x_*)=1$.

\smallskip\noindent
\emph{Reading off the lattice point.}
Take a nonzero Laurent coefficient of $F$, with exponent $a\in L$.
Equivalently expand in the angular Fourier series for fixed $y$.
The Cauchy--Riemann equations give the corresponding coefficient
as a constant times $e^{\ip ay}$, and some constant is nonzero
since $F(x_*)=1$. Outside a large ball in $y$ we have $F=-u$.
Angular Parseval, \eqref{eq:solve} and \eqref{eq:growth} give
\[
 \int_{\norm y_2>R_0}
     \exp\left(2\ip{a-b}{y}-2T h_D(y)
                     -\eps\sqrt{1+\norm y_2^2}\right)\dd y<\infty .
\]
It follows that $a-b\in TD+(\eps/2)B_2^n$. Otherwise strict
separation gives a cone on which the integrand grows exponentially.
Let $\eps\downarrow0$. For fixed $b$ all candidate lattice points
stay in a bounded set, so some $a\in L$ has $a-b\in TD$.
Hence $-b=(-a)+(a-b)\in L+TD$, which proves the assertion
even for asymmetric $D$.
\end{proof}

\end{document}